\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,patterns,decorations.markings,angles,quotes}
\definecolor{ink}{HTML}{162F49}
\definecolor{teal}{HTML}{006E69}
\definecolor{rust}{HTML}{AC461F}
\definecolor{pale}{HTML}{E4F3EF}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,pdfusetitle]{hyperref}
\usepackage[capitalize,noabbrev]{cleveref}
\usepackage{enumitem}
\setlist{itemsep=.25em,topsep=.35em}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\crefname{prop}{Proposition}{Propositions}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{test}[thm]{Finite exclusion}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\crefname{thm}{Theorem}{Theorems}
\crefname{rem}{Remark}{Remarks}
\crefname{defn}{Definition}{Definitions}
\crefname{lem}{Lemma}{Lemmas}
\crefname{cor}{Corollary}{Corollaries}
\crefname{test}{finite exclusion}{finite exclusions}
\Crefname{test}{Finite exclusion}{Finite exclusions}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm{II}}
\newcommand{\Fcap}{C_{\rm f}}
\newcommand{\Kcap}{C_{\rm k}}
\newcommand{\lk}{\operatorname{lk}}

\newcommand{\ev}[1]{\text{\upshape\ttfamily #1}}

\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\pos}[1]{(#1)_+}

\newcommand{\T}{\mathsf T}
\newcommand{\X}{\mathsf X}

\newcommand{\PP}{\mathsf P}

\newcommand{\Left}{\mathsf L}
\newcommand{\Right}{\mathsf R}
\newcommand{\Mid}{\mathsf D}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\title{\bfseries Topology of Short Paper M\"obius Bands}
\author{Hugo Sun}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted proof that a smooth embedded flat paper
M\"obius band of aspect ratio at most $2.23607$ has unknotted centre
line and absolute centre--boundary linking number one. The centre line
alone is unknotted through $2.27$. Both bounds have positive slack.
The first exceeds $\sqrt5$. Above this value the usual
perpendicular-pair estimate no longer gives a positive signed
displacement along the bar. Following the two ends of a ruling
simultaneously gives length tests on short lists of rulings.
For the first bound we construct a section on three pages with a
common line. A first set of cancellations gives an unknot. Further
cancellations give unit absolute linking unless there are two
returns in a prescribed order. For the larger core bound we allow the chosen arc
to turn back across the rulings and construct three separating graphs. The finite exclusions use rational
second-order cone certificates. At $7/4$ we give a proof of both
conclusions using only elementary estimates in place of the
certificates.
\end{abstract}

\section{Introduction}\label{sec:intro}
Which topological features can a short strip of paper carry? Give
\[
 S_\lambda=(\R\times[-1/2,1/2])/\big((t,r)\sim(t+\lambda,-r)\big)
\]
the flat metric. A \emph{paper band} here is the image $M$ of a
smooth isometric embedding of $S_\lambda$ into $\R^3$, smooth up to
the boundary. Its centre line $K$ is the image of $r=0$. Orient $K$
and $\partial M$ by increasing longitudinal coordinate. Write
$j=\lk(K,\partial M)$ in oriented space and $n(M)=|j|$.
Our isotopies are ambient. They need not preserve the metric.

\begin{thm}\label[thm]{thm:main}
Put $\Fcap=2.236070001$ and $\Kcap=2.2700001$.
Every paper band satisfies
\begin{align*}
 \lambda\le\Fcap&\quad\Longrightarrow\quad
     K\text{ is unknotted and } n(M)=1,\\
 \lambda\le \Kcap&\quad\Longrightarrow\quad
     K\text{ is unknotted}.
\end{align*}
In the first range the band is smoothly isotopic to the standard
one-half-twist band or its mirror. Both assertions remain true
with the indicated cutoffs increased by a common $\eta>0$.
\end{thm}

The last digits provide room to work on a slightly narrower strip
at $2.23607$ and $2.27$. This gives distinct endpoints on different
rulings. To include the displayed cutoffs themselves we prove
stability of the finite exclusions. The framing tests use $\Fcap$
to set their domains. The spatial tests for the core have fixed
domains through $2.271$ and give a little extra room quantified
in \cref{rem:floor}. We never take a limit of embedded bands.
All finite decimals used as bounds denote rationals.

\begin{cor}\label[cor]{cor:inf}
For odd $n\ge3$ let $\lambda_n$ be the infimum of $\lambda$ at
fixed $n(M)=n$, with or without the additional requirement that
$K$ be unknotted. Then
\[
 \lambda_n\ge\Fcap+\eta>\Fcap>2.23607>\sqrt5.
\]
The same lower bound holds for the infimum with knotted boundary.
The infimum over bands with knotted centre line is at least
$\Kcap+\eta$.
\end{cor}

Indeed an individual exception has $\lambda>\Fcap+\eta$ in
the first case and $\lambda>\Kcap+\eta$ in the second. Passage
to an infimum gives weak inequalities. The strict comparison with
$\sqrt5$ follows by squaring. The topological assertion used here
is explained below. In these conventions a knotted boundary is
equivalent to a knotted core or $n(M)\ge3$.

\smallhead{Background}
Schwartz proved the sharp universal inequality $\lambda>\sqrt3$
\cite[Theorem 1.1]{Schwartz} and a quantitative Hausdorff estimate
near equality \cite[Theorem 1.2]{Nearly}. Even uniform approximation
of a curve leaves room for local knotting. We use the order of the
generators and distances in the whole strip.
Brown and Schwartz define multi-twisting by a knotted \emph{boundary}.
They obtained an upper bound of $3$ for the corresponding infimum and
conjectured a matching lower bound
\cite[Theorem 1.1 and Conjecture 1.2]{Brown}. They also discuss a
qualitative gap above $\sqrt3$ \cite[\S3.3]{Brown}, without a value
for the gap. Here the lower bounds are explicit and the topological
conclusions use properties of the whole embedding.

Qualitative realizability is quite flexible. Kurono and Umehara
construct rectifying developables of arbitrary isotopy type
\cite[Theorem B and Proposition 1.14]{KU}. The width available
around the geodesic centre line matters for a length bound.
There are upper bounds uniform in the number of half-twists
\cite[Theorem 1]{Hennessey}, \cite[Corollary 12]{Denne}. Folded
ribbon models, where one specifies crossing data in a flat diagram,
have their own linking constraints \cite[\S4]{Folded}. We work
directly with smooth surfaces. For small twist numbers,
Yaromych reports explicit shorter constructions. His
three-twist example below $2.9256$ contradicts the conjectured
lower bound of $3$ \cite[Theorem 1 and Corollary 2]{YarShort}.
A subsequent preprint gives $\lambda_3\le 2.8219$ even with
unknotted centre line \cite[Theorem 1 and Table 1]{YarMore}. There is also a general
lower bound in terms of the bridge number $b(K)$,
$b(K)\le 4.4\lambda+1$ \cite[Theorem 1(a)]{YarBridge}.
The small-bridge-number range is important here. In particular the
boundary of a narrow standard band with three half-twists is
knotted although its centre line is round. Related inequalities for
cylinders \cite[Theorems 1.1 and 1.3]{Cylinder} concern a different
identification of the ends.

\smallhead{What has to be controlled}
Start with a pair of straight rulings whose supporting lines meet
orthogonally, as in \cite[Lemmas 1.3 and 1.4]{Schwartz}.
Cut at one of them, the bar. In \cref{sec:rulings} the signed
longitudinal displacement $m$ along the cut satisfies
\[
                      m\ge (5-L^2)/(2L)
\]
for the working length $L$. This explains the role of $\sqrt5$
in the estimates. Nothing here suggests a change in topology at
that value.

The first proof uses a section meeting every ruling exactly
once. In projection it follows three paths, switching at a common
point. Straightening the paths gives a three-page
presentation (see Yoo \cite[\S\S1--2]{Three}, who credits
Dynnikov).
There can be many switches. A push to the boundary sees
both their heights and their order. The two outer paths may bend
at a ceiling, making it easier to find the section and harder to
recognize harmless returns. We show that the same cancellations
that control the signed linking calculation are moves of the
actual knot. Additional arcs on the pages then let us flatten
all but one closing arc. This already gives an unknot. Excess
linking requires two returns in a prescribed order, yielding a
further length test. At $7/4$ elementary estimates
suffice in place of all the certificates. For this shorter proof read the
bar and leg estimates in \cref{sec:rulings}, the topological tools,
the page conventions of \cref{sec:pages} and the diagram argument
through \cref{lem:ordered}, then go to \cref{sec:hand}.

The second proof gains length by asking only for an unknot.
We find a proper arc in the cut disk using three graphs. Its
outer pieces can be moved on their graphs until they and the
closing bar project without overlap. The middle piece lies on
the graph over this projection. Each proof is independent of
the other beyond the common preliminaries. The first bound
alone uses about a third of the terminal cells. Its knot conclusion
needs neither the middle-return exclusions nor the spatial proof.

A precedent for sampling rulings to obtain finite length tests
is Schwartz's work on tensegrities \cite[\S3]{Tensegrity}.
We cite that superseded version only for the method.
In both our arguments the obstructions involve only finitely many
samples, even when the original projection has infinitely many
tangencies. We state the numerical exclusions at their points of
use. The appendices and the supplementary verification programs
specify their reductions to affine and norm inequalities. Interval
subdivisions and dual vectors are input data. Correctness requires
no numerical optimiser or floating-point tolerance.

\smallhead{Framing conventions}
This classification is classical. For the piecewise linear case
see Schubert's account of Kyle \cite{KyleReview}. For closed
strips see R{\o}gen's account of work with Randrup
\cite[Definition 3 and discussion after Proposition 4]{Rogen}.
There and in \cite[after (1.5) and proof of Theorem 2.4]{KU}
the twisting number is half the signed linking number.
See also \cite[remark after Lemma 3]{YarShort} for the normal
line argument with unknotted core. We give the smooth
argument needed for the corollary.
Choose normal disk coordinates along a smooth knot, using a
zero-linking longitude. A periodic normal frame exists by
compensating the final rotation of a frame transported round the
knot. Twisting the frame by one turn adds a meridian to its
longitude, so gives the stated normalization. A meridian oriented
by the normal plane links once, by its disk. In these coordinates
a transverse line along the knot has a lifted angle whose change
is $j'\pi$. For the line obtained by projecting the transverse
derivative of a M\"obius band to the normal plane this derivative
never vanishes and reverses after one circuit. Thus $j'$ is odd.

Shrink the band in its material fibres, keeping the centre fixed.
In tubular coordinates we can then interpolate to the linear
normal band. In detail, take half-width $\rho$, use a fixed
parameter $|r|\le1$ and divide normal coordinates by $\rho$.
The rescaled maps converge in $C^1$ to
$(t,r)\mapsto(t,rV(t))$ with $V$ the projected derivative.
The base displacement is taken in a small real lift. Linear
interpolation in these coordinates consists of embeddings for
small $\rho$, by compactness, local injectivity in finitely many
charts and separation off the diagonal. Undo the scaling.
Normalizing the lengths and interpolating the lifted angle to
constant speed are further isotopies. Smooth isotopies of these
compact submanifolds extend to space by extending their velocity
in local charts with a partition of unity and a compact cutoff,
then integrating. At a boundary use smooth extensions across the
edge in the charts.

The same ambient isotopy carries the boundary. In a full
boundary traversal the lifted angle changes by $2j'\pi$.
Thus the boundary on the tube has two longitudinal turns and
$j'$ meridional turns. Linking is additive on these classes
by degree on the product with the core, so $j'=j$. For an unknotted core first take it smoothly
to a round circle and apply this construction there. We obtain
the standard band with $j$ signed half-twists. Reflection reverses
$j$. Its boundary is the torus knot of type $(2,j)$, unknotted
for $|j|=1$ (one longitudinal turn in the complementary solid
torus in $S^3$), and nontrivial for $|j|\ge3$ since the knot
group surjects onto $\Z/2*\Z/|j|$
\cite[Example 1.24]{AT}. In particular a calculation
of $j$ alone cannot complete the proof.

For completeness, if the boundary is an unknot then the core
must also be one. In the thin normal model take a spanning disk
for the boundary and a slightly larger concentric tube about
$K$, with torus $T$ transverse to the disk (a regular radius).
Some intersection circle is essential on $T$. Otherwise cap
the inner boundaries of the disk region adjacent to $\partial M$
by maps into $T$, contracting $\partial M$ in the tube in spite
of its winding number two. Take an innermost essential circle on the disk. In its
subdisk keep the region next to this circle and cap its
remaining boundary circles by maps into $T$. These loops are
inessential by the choice of circle. This gives a contraction
on one closed side of $T$, away from $\partial M$. Its class is primitive \cite[\S2C, pp.~19--20]{Rolfsen}.
On the inside it would have to be a meridian, linking $\partial M$
twice, which is impossible. On the outside it links $K$ zero
times, so is a zero-linking longitude up to sign. Its contraction
gives an unknot by the disk argument of \cref{sec:tools}.

\section{The two moving endpoints}\label{sec:rulings}

\subsection{A complete ordered family}
We give the details of the ruling construction, including at flat
points, since we need a differential identity on the added rulings.
Compare \cite[\S2.1]{Schwartz} and
\cite[\S3, Lemma 6]{YarBridge}.

Lift the isometry to the open strip. Its second derivative is
normal because the domain coordinates are Euclidean. The Gauss
equation gives $\operatorname{rank}\ii\le1$. At a nonflat point
choose a local unit kernel field $V$ of angle $\theta$, let $J$
be its positive quarter turn, and put
$\ii=\mu J^*\otimes J^*$. Codazzi (symmetry of the two derivative
slots, obtained also by differentiating the second derivatives
against the normal) with final slot $V$, then $J$, gives
\[
 V\theta=0,\qquad V\mu=-\mu J\theta.
\]
Indeed $(\nabla_V\ii)(J,V)=-\mu V\theta$ and
$(\nabla_J\ii)(V,J)=-\mu J\theta$.
Thus $[V,J]=-(J\theta)J$ and $V(J\theta)=-(J\theta)^2$.
On the straight integral line, in signed arclength $\sigma$,
\[
                  \mu(\sigma)=\mu(0)/(1+\sigma J\theta(0)).
\]
The formula continues in overlapping oriented charts. At a finite
interior end the curvature could neither vanish nor have a pole,
so the line continues. The entire differential of the lift is
constant on the line, since every second derivative with one slot
$V$ vanishes. A horizontal line is impossible by periodicity
after two deck steps. Each such line therefore joins the two edges.

Choose the positive transverse direction from one edge to the
other. Write these lines in developed coordinates as
$\xi=t+s(t)r$. There is at least one, since an affine lift is
impossible. Two different lines cannot meet in the interior by
uniqueness. Comparing their orders at $r=\pm1/2$ gives
$|s(t)-s(t')|\le2|t-t'|$. Extend $s$ to the closure and interpolate
affinely in each gap. The set of original midpoint times is
invariant under addition of $\lambda$, and
$s(t+\lambda)=-s(t)$ throughout. All gaps are bounded. The open
trapezoid between their limiting lines is flat, since any nonflat
point in it would give a line between them. Its differential is
constant. Continuity handles both limiting lines and the endpoints
on the edges. For fixed interior $r$, the function
$t\mapsto t+s(t)r$ is strictly increasing and onto, since $s$ is
bounded. This constructs a continuous family covering the strip
even for a non-discrete flat set.

\smallhead{The working strip}
Trim symmetrically to width $1-\eps$, $0<\eps<1$, and rescale
domain and image to width one. Denote the new length by
$L=\lambda/(1-\eps)$. In the rescaled coordinates the slope has
Lipschitz constant at most $2(1-\eps)$. The two edge parameters
therefore increase bi-Lipschitzly with midpoint time. The rulings
give a homeomorphism of interval bundles, with disjoint ends on
distinct fibres. The two original and trimmed boundaries cobound
an annulus disjoint from the unchanged core before rescaling.
Hence absolute linking and core type are preserved. Given
any upper bound strictly larger than $\lambda$, we can choose
$\eps$ so that $L$ still lies below that bound.

\subsection{The bar and leg}\label{sec:chart}
Write $c(t)$ for the midpoint and $V(t)$ now for the spatial
unit ruling direction in increasing transverse coordinate. They
are periodic and antiperiodic respectively. On $\R\times[0,L]$ set
\[
 \Phi(t,\sigma)=\big(V(t)\cdot V(t+\sigma),\
   \det(c(t+\sigma)-c(t),V(t),V(t+\sigma))\big).
\]
It equals $(1,0),(-1,0)$ on the bottom and top, and changes
sign under $(t,\sigma)\mapsto(t+\sigma,L-\sigma)$. If nonzero,
it has a continuous argument zero on the bottom, hence a constant
odd multiple $k\pi$ of $\pi$ on top. The change of argument
under the substitution is a continuous odd multiple of $\pi$,
yet on the edges it is $k\pi$ and $-k\pi$. Thus two distinct
rulings have perpendicular, coplanar supporting lines.

At least one misses their intersection. Call it the \emph{leg},
the other the \emph{bar}, and cut at the bar. Choose coordinates
$(x,w,z)$ with the bar on the $x$-axis, the leg on the positive
$w$-axis, and orient the two edge paths $E,F$ so that $E$ visits
the far end of the leg. Choose increasing transverse coordinate
from $E$ to $F$ and orient $x$ from the initial $E$ to the
initial $F$. Write $p,q$ for arclengths travelled along $E,F$.
The following table suppresses zero $z$ coordinates.
\begin{equation}\label{eq:chart}
\begin{array}{c|ccc}
 & E & F & (p,q)\\ \hline
 S & P=(-a,0)& Q=(b,0)&(0,0)\\
 \text{leg} & X=(0,y+d)&Y=(0,y)&(u,v)\\
 T & Q&P&(L+m,L-m)
\end{array}
\qquad y>0,\quad d>0,\quad a+b>0 .
\end{equation}
Here $m$ is the initial signed slope. Translating the developed
longitudinal coordinate puts the two lifts at $p,m+q$. One
deck step gives the last row. With $s$ the current slope and $n$
the leg slope (distinct from the invariant $n(M)$),
\begin{equation}\label{eq:slopes}
 s=m+q-p,\qquad n=m+v-u,\qquad
 |F-E|^2=1+s^2,\qquad d^2=1+n^2,\qquad (a+b)^2=1+m^2 .
\end{equation}
The two closed halves from start to leg and leg to finish are
$A,B$. We often read a half locally from its bar to the leg,
reversing time and reflecting $x$ on $B$. The transformation is
\begin{equation}\label{eq:reverse}
 (a,b,p,q,m,n,s)\longmapsto
 (b,a,L+m-p,L-m-q,m,-n,-s).
\end{equation}
Both choices of sign for $z$ are available.

\begin{figure}[tb]
\centering\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,edge/.style={ink,very thick,-{Stealth[length=2mm]}},ruling/.style={teal,very thick}]
 \fill[pale] (0,0)--(.65,2.3)--(5.06,2.3)--(5.71,0)--cycle;
 \draw[gray!55] (-.26,0)--(6.17,0) (-.26,2.3)--(6.17,2.3);
 \draw[edge] (0,0)--(2.85,0);
 \draw[edge] (2.85,0)--(5.71,0);
 \draw[edge,rust] (.65,2.3)--(2.93,2.3);
 \draw[edge,rust] (2.93,2.3)--(5.06,2.3);
 \draw[ruling] (0,0) node[below left]{$P$}--(.65,2.3) node[above]{$Q$}
 (5.71,0) node[below right]{$Q$}--(5.06,2.3) node[above]{$P$}
 (2.85,0) node[below]{$X$}--(2.93,2.3) node[above]{$Y$};
 \draw[teal] (1.57,0) node[below]{$E$}--(2.02,2.3) node[above]{$F$};
 \draw[dashed,gray] (.325,1.15)--(5.385,1.15);
 \node[ink,above] at (1.14,0) {$p$};
 \node[rust,below] at (1.4,2.3) {$q$};
 \node[teal,left] at (.37,1.32) {$m$};
 \node[teal,right] at (5.38,1.25) {$-m$};
 \node at (2.45,1.65) {$A$}; \node at (4.10,1.65) {$B$};
 \begin{scope}[shift={(9.42,.02)},scale=1.12]
 \draw[ink!45,->] (-1.95,0)--(2.05,0) node[right]{$x$};
 \draw[ink!45,->] (0,-.45)--(0,2.92) node[right]{$w$};
 \draw[edge,densely dotted] (-1.16,0) .. controls (-1.25,1.02) and (-.45,2.23)..(0,2.48139);
 \draw[edge,densely dotted] (0,2.48139)..controls (.53,2.18) and (1.26,.95)..(1.23008,0);
 \draw[edge,rust,densely dotted] (1.23008,0)..controls (1.11,.68) and (.49,.55)..(0,.18);
 \draw[edge,rust,densely dotted] (0,.18)..controls (-.5,.66) and (-1.04,.55)..(-1.16,0);
 \draw[ruling] (-1.16,0) node[below]{$P$}--node[pos=.18,below]{$a$}node[pos=.85,below]{$b$}(1.23008,0) node[below]{$Q$};
 \draw[ruling] (0,.18)node[above left,xshift=-8pt,yshift=6pt]{$Y$}--node[right]{$d$}(0,2.48139)node[above left]{$X$};
 \draw[ink!65] (.108,0)--(.108,.108)--(0,.108);
 \draw[ink!75,thin] (0,.18)--(-.37,.57);
 \draw[ink!75,thin] (.075,.08)--(.42,-.59) node[below] {$y$};
 \end{scope}
\end{tikzpicture}
\caption{Material coordinates (left) and the perpendicular pair in
space (right), schematically. Corresponding endpoints at the cut
are identified crosswise. The dotted curves indicate the order along the two edge
paths. Their shapes are schematic.}
\label{fig:chart}
\end{figure}

\subsection{Chord and slope bounds}
Each ordered increment of $p,q$ dominates the corresponding
spatial chord. Straight segments between lifts in the developed
strip give, for any two samples $i,j$,
\begin{align}
 |F_j-E_i|^2&\le 1+(m+q_j-p_i)^2,\label{eq:ef}\\
 |E_i-E_j|^2&\le 1+(L-p_i+p_j)^2,\qquad
 |F_i-F_j|^2\le 1+(L-q_i+q_j)^2 \quad(i\ge j).
 \label{eq:opp}
\end{align}
For \eqref{eq:opp} use one deck step on the earlier endpoint.
In particular, for any shorter boundary distance $t\le L$ the
spatial distance is at most
\begin{equation}\label{eq:diam}
 \min\{t,\sqrt{1+(L-t)^2}\}\le R(L)=(L+1/L)/2 .
\end{equation}
Here $L\ge1$ by any ruling and the shorter boundary arc between
its ends. Thus $|s|\le M(L)=(L-1/L)/2$. Since $y+d>1$ the chords
to $X$ give $|a|,|b|\le M(L)$. Throughout $L\le2.271$, so
$M(L)<1$ and $a,b>0$.

Reflecting the second of the chords $PX,XQ$ in the horizontal
through $X$ and using triangle inequality gives
\begin{equation}\label{eq:first}
 L+m\ge\sqrt{(a+b)^2+4(y+d)^2}>\sqrt{5+m^2+4n^2}.
\end{equation}
Hence $m>(5-L^2)/(2L)$ and comparison with $M(L)$ gives
$L>\sqrt3$. The first inequality still gives $m>0$ at
$L=\sqrt5$. We shall use it with a negative right hand side too. Since $\max(a,b)\ge1/2$,
$(y+d)^2\le R(L)^2-1/4$. Take $\gamma=5/2$ throughout, or
$\gamma=3$ for $L\le\Fcap$. Then $y<3/8$ or $y<1/4$,
respectively, and $2dy\ge(\gamma^2-1)y^2$. Both first-edge
lengths $u,L+m-u$ to $X$ exceed $1>m$, so $u-m,L-u>0$. Applying \eqref{eq:opp} to them
and using $(y+d)^2\ge1+n^2+\gamma^2 y^2$ gives
\begin{equation}\label{eq:leg}
 L-u\ge\norm{(a,n,\gamma y)},\qquad u-m\ge\norm{(b,n,\gamma y)}.
\end{equation}
Adding gives $(L-m)^2\ge1+m^2+4n^2$ and, together with
\eqref{eq:first}, $4n^2\le L^2-3$.

\begin{lem}[Travel on one half]\label[lem]{lem:half}
On either half the sum of the two travelled lengths is at least
$\sqrt{.4}+\sqrt{1.11}>1.685$.
\end{lem}
\begin{proof}
On $B$ write $u'=L+m-u$, $v'=L-m-v$. Then
$u'-v'=m+n$, $u'\ge\sqrt{b^2+1+n^2}$ and $v'\ge a$.
To cancel the signed leg slope, for $0<\alpha<1/2$ use on
the first chord the vector $(1-\alpha,\sqrt{4\alpha-\alpha^2},\alpha)$
of length $1+\alpha$. We get
\begin{align*}
 u'+v'&=(1+\alpha)u'+(1-\alpha)v'-\alpha(m+n)\\
 &\ge (1-\alpha)(a+b)+\sqrt{4\alpha-\alpha^2}-\alpha m\\
 &\ge \sqrt{1-2\alpha}+\sqrt{4\alpha-\alpha^2},
\end{align*}
where the last inequality uses $(a+b)^2=1+m^2$ and
Cauchy--Schwarz again. Take $\alpha=.3$ and reverse the
chart for $A$.
\end{proof}

\subsection{A curve with lightlike velocity}\label{sec:causal}
Use the clock $\tau=p+q$, twice elapsed midpoint time. Primes
below denote almost everywhere derivatives. The common
longitudinal derivative $U$ on a ruling is a spatial unit vector.
With $D=F-E$ we have
\begin{equation}\label{eq:light}
 E'=p'U,\quad F'=q'U,\quad D'=s'U,\quad
 D\cdot U=s,\qquad |s'|\le1 .
\end{equation}
Indeed the developed displacement is $(s,1)$. In particular
\begin{equation}\label{eq:sphere}
 \left|\left(D/|D|\right)'\right|=\frac{|s'|}{1+s^2}.
\end{equation}
Absolute continuity suffices throughout. If $T$ is the clock
duration between two samples with ruling angle $\theta$ and
slope magnitudes $r,t$, then
\begin{equation}\label{eq:ramps}
 T\ \ge\ \theta+G(r)+G(t)-2G\big(\pos{r+t-T}/2\big),
 \qquad G(r)=r-\arctan r\quad (r\ge0).
\end{equation}
Indeed $T-\theta$ dominates the integral of
$s^2/(1+s^2)=G'(|s|)$, and $|s|$ dominates the two ramps
$r-\tau,t-T+\tau$ in local time. Their maximum with zero gives
the displayed correction by integration, since $T\ge|r-t|$.

We record a second consequence that will be used in several
coordinate systems. A vector $(t,x,P)$ is \emph{future} if
$t\ge\norm{(x,P)}$. These vectors form a convex cone. A linear
map preserving $t^2-x^2-|P|^2$ and the future cone is called a
Lorentz change of coordinates.

Lift the two endpoint paths to $\mathcal E=(p,E)$ and
$\mathcal F=(m+q,F)$. Their increments are future and
$\mathcal U=\mathcal F-\mathcal E=(s,D)$ has square one in the
form $\langle Z,Z\rangle=\X^2+|\PP|^2-\T^2$. Its own time
coordinate need not increase.

\begin{lem}[Crossing estimate]\label[lem]{lem:reflection}
In any Lorentz coordinates $(\T,\X,\PP)$, suppose
$\X(\mathcal U)$ changes weak sign between ordered samples $i,j$.
Write $\mathcal U_+=\mathcal U_i+\mathcal U_j$ and let $J$
range over the two lifted endpoint increments. Then
\begin{equation}\label{eq:reflect}
  2\le|\PP(\mathcal U_+)|+
       \sum_J\sqrt{\T(J)^2-\X(J)^2}.
\end{equation}
More generally, split each $J=J^-+J^+$ at the same intervening
zero $k$ of $\X(\mathcal U)$ and take $v$ in the direction of
$\PP(\mathcal U_k)$, of unit length. For $\alpha^2+\beta^2=1$,
$\beta>0$ and arbitrary $\rho$, put
$Q=-\alpha\T+\rho\X+v\cdot\PP$. Then
\begin{equation}\label{eq:generalcross}
            2\beta\le Q(\mathcal U_+)+\sum_J|Q(J^--J^+)|.
\end{equation}
\end{lem}
\begin{proof}
At $k$ the transverse length is $\sqrt{1+\T(\mathcal U_k)^2}$,
at least $\alpha\T(\mathcal U_k)+\beta$ by Cauchy--Schwarz.
Thus $Q(\mathcal U_k)\ge\beta$. Now $2\mathcal U_k-\mathcal U_+$
is the difference of the two deviations $J^--J^+$, proving
\eqref{eq:generalcross}. Set $\alpha=\rho=0$. Reflect the
transverse component of $J^+$ and add $J^-$. The result is
future with the same time and $\X$ as $J$, bounding
$|\PP(J^--J^+)|$ by the square root in \eqref{eq:reflect}.
\end{proof}

For example, read a whole half locally. Take positive
$c,\sigma$ with $c^2+\sigma^2=1$, rotate to axes
$T=(c,-\sigma,0)$, $N=(\sigma,c,0)$, and the $z$ axis. Boost
along $T$ with velocity $r$, $|r|\le1/2$, writing
$k=\sqrt{1-r^2}$. Thus $(t,\xi)$ in time and the $T$ direction
becomes $((t-r\xi)/k,(\xi-rt)/k)$. Use $N$ for $\X$. Its
component changes sign from bar to leg, so \eqref{eq:reflect}
gives
\begin{align}
 2k&\le c(a+b)+\sigma d-r(m+n)+\sum_J R_J ,
 \label{eq:whole}\\
 \norm{(R_J,kN\cdot v_J)}&\le t_J-rT\cdot v_J,\qquad
 J=(t_J,v_J).\nonumber
\end{align}
Take the positive roots, allowing zero, in the second line.
The first three terms on the right have positive sum since
$c+\sigma\ge1$ and $|m|,|n|<1$. Here
$v_{\mathcal E}=(a,y+d,0)$ and $v_{\mathcal F}=(-b,y,0)$
with $t_{\mathcal E}=u,t_{\mathcal F}=v$ in local notation.
We use this elementary compatibility test, and versions adapted to
shorter intervals in \cref{app:supports}, without having to guess a
time $k$ for the crossing.

\section{Topological tools}\label{sec:tools}

Both proofs replace the centre line by a more convenient simple
closed curve. We use ambient homeomorphisms to recognize its knot
type. All computations of linking use a disjoint pair of curves.

\smallhead{Linking}
We use the degree of the normalized difference on the product of
the two parameter circles, with sign chosen so that a positive
meridian links once \cite[\S5D, definitions (5), (6) and
Theorem 5]{Rolfsen}. Thus simultaneous deformations through
disjoint pairs preserve linking. If the first curve bounds a sum
of oriented disks, one can instead count signed intersections
of the second curve with this sum. For the applications here
the second curve avoids the disk boundaries and meets disk
interiors only in isolated crossings. In fact, on the product
of each parameter disk with the other circle, take the difference
map to $\R^3$. The degree on the boundary after normalization
is the sum of its local degrees at zero, by excising small
neighbourhoods of the preimages. Summing over disks cancels
common boundary portions with opposite orientations. This proof
allows continuous maps and uses local degree only where a
crossing actually occurs.

\smallhead{Regular values}
For a smooth map of a surface into the plane the critical values
have area zero. On a compact coordinate square cover the critical
set by mesh squares of side $l$ meeting it. Each image lies within
$o(l)$ of a line segment of length $O(l)$ by uniform differentiability,
giving total area $o(1)$. Exhaust the charts by such squares.

\smallhead{Moving arcs}
We recall the planar facts used here. By the planar
Jordan--Schoenflies theorem \cite[\S2A, 1--5]{Rolfsen}
(see also \cite[p.~169, after Proposition~2B.1]{AT})
a crosscut of a disk can be taken
to another with the same ends by a homeomorphism fixed on the
boundary. Indeed the two subdisks have corresponding Jordan
boundaries, and a prescribed boundary identification extends
by radial extension in disk coordinates. A simple arc from
a boundary point to an interior marked point can likewise be
sent to another with the same ends. Continue each arc from
the marked point to a common second boundary point and use the
crosscut construction with the mark respected. Only the arcs \emph{requiring continuation} need further comment.
Before a change of plane coordinates these are regular smooth
arcs with at most finitely many corners, locally graphs in
suitable coordinates at the corners. Continuations may be carried
through a plane homeomorphism. A thin strip along the arc
with an end cap at the mark allows passage around the mark from
one side to the other, so the remaining open disk is connected.
Start in the cap, then join to the boundary by a simple polygonal
path off the original arc. Equivalently, to see connectedness,
a path meeting the strip can be detoured along its two long edges
and cap. Such strips follow from smooth graph charts and disjoint
small corner disks, using compactness away from adjacent pieces.
For two interior endpoints in the plane use the same construction
in a large disk, continuing both ends to the boundary. These
homeomorphisms can have compact support in the plane or closed
half-plane. The boundary-fixed disk maps are isotopic to the
identity by shrinking their supports radially (Alexander's trick).
A fixed interior mark stays fixed if made the centre.

\smallhead{Moving a section}
Any continuous interior section of the ruling bundle is ambiently
homeomorphic to $K$. Send its point in each fibre to the midpoint
by the increasing two-piece linear map fixing the ends and interpolate
with the identity. This respects the bundle reversal. In general
a boundary-fixed isotopy of the surface extends to space in its
tubular normal interval bundle. Lift the base
isotopy starting at the identity to the two choices of unit
normal by path lifting. At each absolute normal distance apply
it up to a time tapered to zero near the outer faces, preserving
distance. The base maps fix the boundary, so this extends by
identity also over the side faces.

\smallhead{Closing by a tent}
Suppose an arc lies in a plane and joins the ends of a triangular
arc with apex at depth one on one side. Suppose the orthogonal
projection of the triangular arc is a segment, the apex projecting
to its midpoint. For the plane arc use a simple arc as in the
preceding planar construction. The union is an unknot. Indeed
choose a compactly supported plane homeomorphism $\varphi$ fixing
the ends and taking the plane arc to the segment.
With the tent apex over the origin, extend at depth $0\le t<1$
by
\[
                        u\longmapsto (1-t)\varphi(u/(1-t)).
\]
This fixes the tent sides, extends by identity at and beyond
depth one, and by the product map on the other half-space.
We have obtained a plane triangle.

\smallhead{Return to the smooth category}
Once $K$ is ambiently homeomorphic to a plane circle,
$\pi_1(\R^3\setminus K)$ is cyclic, as for a round
circle. Indeed the complement of a tubular neighbourhood in
$S^3$ in that case is a solid torus, and deleting a point in a
three-manifold does not change its fundamental group by van
Kampen. Linking with $K$ maps this cyclic group onto $\Z$ by
a meridian. The zero-linking longitude is therefore nullhomotopic
in the exterior, a deformation retract of the complement. By
Dehn's lemma \cite[Corollary 3.2]{Hatcher} it bounds an embedded
smooth disk there. Attach the radial annulus to $K$ in its
tube and smooth along the collar. The resulting smooth disk gives
a smooth isotopy of its boundary to a small circle, by shrinking
in disk coordinates and straightening in a graph chart. This
isotopy extends as in \cref{sec:intro}.

\section{A section for the framing}\label{sec:framing}
Use orthogonal projection in the bar chart. Write $e,f$ for the projections of $E,F$ to $(x,w)$,
$\Delta=f-e$, and $\epsilon=+1,-1$ on $A,B$. We read each
half from its bar with local abscissa $\epsilon x$.
In this section take $L\le\Fcap$. Put
\[
 m_0=(5-\Fcap^2)/(2\Fcap),\quad m_1=M(\Fcap),\quad
 D_*=R(\Fcap),\quad N=.707109 .
\]
Then $m_0\le m\le m_1<1$, $|n|\le N$ and $|s|\le m_1$.
In particular $m_0<0$.

\subsection{Trials and a central interval}
Every half costs at least $\pi/2$ in the clock $p+q$, by
\eqref{eq:sphere}. At a ruling with
$\epsilon\Delta_x\le0,\Delta_w\ge0$, the angles to the bar and
leg are both at least $\pi/2$. This is impossible since
$2\Fcap<3\pi/2$. Thus the projection is never zero, and its
clockwise angle from local east stays in $(-\pi/2,\pi)$.
Also
\begin{equation}\label{eq:elevation}
               |z_E|+|z_F|\le \Fcap-\pi/4<2 ,
\end{equation}
since travel on either side in the same half dominates the left
side.

Take the first occurrences, in local time, of directions
$(1,-c)$ with
\[
                  c=W=5/4,\qquad c=R=37/20 .
\]
Call these trials one and two. They exist in this order by
continuity. Through each first occurrence, directions stay in
the sector from $(1,-c)$ counterclockwise to local north with
strictly positive local horizontal component. Call the part
from trial one to the leg \emph{central}. Write
\[
              M_f=\max f_w,\qquad h_0=\max(.07,M_f),
              \qquad k=.31 .
\]

\begin{test}[Central inequalities]\label[test]{test:central}
We have $M_f<.63$. On both central intervals
\begin{equation}\label{eq:central}
       e_w>\max(.145,h_0),\qquad e_w-f_w> k|\Delta_x|.
\end{equation}
\end{test}

\smallhead{A direct bound on the maximum}
We can rule out $f_w\ge.63$ by hand. Orient the offending half
first. At the sample let $T=u+v-p-q$ and $\delta=e_w-f_w$.
If $\delta\le0$, the one-ended ramp estimate in the proof of
\eqref{eq:upcone} gives $T+\delta\ge\pi/2$. If
$0\le\delta\le.5$, the angle to the leg is at least
$\arccos\delta$. Since $\arccos x+x$ is nonincreasing on $[0,1]$,
\[
                   T+\delta\ge\pi/3+.5>1.53.
\]
In either case $p+q+T\ge 2f_w+1.53$.

Suppose now $\delta>.5$, so $e_w>1.13$. Apply the diameter
estimate to $E$ from both bar ends. Since one horizontal
difference is at least $1/2$, we have $e_w<1.25$, hence
$\delta<.62$. Also $|e_x-b|<.75$ since
$D_*^2<1.13^2+.75^2$. Thus $e_x+a>.25$ and
$p\ge\sqrt{e_w^2+.25^2}>e_w+.02$. On the unit circle, the
two equal chords spanning an angle $\arccos(.62)$ together have
length $2\sqrt{.2}$, since the cosine of the half angle is $.9$.
Consequently
\[
       T+\delta\ge\arccos(.62)+.62>1.51.
\]
This again gives $u+v=p+q+T>2f_w+1.53$. Adding the opposite
half from \cref{lem:half} gives $2L>4.475$, impossible.

The remaining exclusions in this section and in \cref{sec:obstructions}
are proved in \cref{app:travel,app:frametests} by the method of
\cref{sec:certificates}. In particular \eqref{eq:central}
imposes no constraint on a ruling merely because its direction
resembles a central direction. Its time relative to a first
occurrence matters.

\subsection{A vertical line between the barriers}
We would like to use the horizontal line $w=h_0$, lifted slightly,
as a separating graph. Its success depends on where we put a
central vertical. The following linear predictor uses the two
bar offsets, the signed leg slope, and the imbalance of the
two first-edge lengths. In the high case we also use the half
on which a peak occurs.
\begin{gather}
 S_0=.46(b-a)-.02n-.03(2u-L-m),\nonumber\\
 (S,r)=\begin{cases}
 (S_0,.165)&M_f\le .07,\\
 (S_0+.1\epsilon_t M_f,.165+.14M_f)& M_f>.07,
 \end{cases}\label{eq:predict}
\end{gather}
where $t$ is any fixed attaining time. Reversal uses the same
peak, exchanging the assigned half even at the leg, so $S$
changes sign and $r$ is unchanged. These coefficients are
choices for the estimates, with no optimality claim.

Put $S_\epsilon=\epsilon S$. On each half define four numbers.
\begin{itemize}
\item $E_\epsilon$ is the maximum local first abscissa at a time
at or before \emph{some} occurrence of $e_w=h_0$ before trial one.
\item $P_\epsilon,F_\epsilon$ are the minima of the local second
abscissa up through trial one, respectively trial two.
\item $J_\epsilon$ is the larger of the two local abscissae
$\epsilon e_x+(e_w-h_0)/c$ at which the trial lines meet the
horizontal level.
\end{itemize}
The first maximum exists since $e_w$ goes from zero to above
$h_0$ by trial one, and the condition on two ordered times is
compact. The other extrema are also attained.

\begin{test}[Position]\label[test]{test:position}
\begin{equation}\label{eq:barriers}
\begin{gathered}
 E_\epsilon<S_\epsilon<P_\epsilon,\qquad
 \max(E_\epsilon,S_\epsilon-r)<\min(F_\epsilon,J_\epsilon),\\
 F_++F_->0,\qquad F_\epsilon+J_{-\epsilon}>0 .
\end{gathered}
\end{equation}
\end{test}

\smallhead{Flat case}
If $J_++J_->0$ use the open interval
\begin{equation}\label{eq:open}
 |Z-S|<r,\qquad
 E_\epsilon<\epsilon Z<\min(F_\epsilon,J_\epsilon)
                 \quad(\epsilon=\pm1).
\end{equation}
Every lower bound is strictly below every upper bound by
\eqref{eq:barriers} and the case condition. Take $Z_0$ nearest
to $S$ in the closure. Note the implication
\begin{equation}\label{eq:active}
 \epsilon Z_0<S_\epsilon\quad\Longrightarrow\quad
 \epsilon Z_0=\min(F_\epsilon,J_\epsilon),
\end{equation}
since the other local upper bounds exceed $S_\epsilon$.
At an interior choice the bar straddles the vertical by the
inclusion of bar endpoints in the extrema. The second endpoint
is strictly on its local right through trial two. At least one
trial line on each half is above $h_0$ at that vertical.

\smallhead{Conflicting trials}
If $J_++J_-\le0$, consider the two functions
\[
 B_\epsilon(Z)=\max_{c=W,R}
       \{ e_w(c)+c\epsilon(e_x(c)-Z)\},
\]
evaluated at the trials on their own halves. On $[J_+,-J_-]$
one decreases from $h_0$ while the other increases to $h_0$.
Use their unique intersection $(Z_0,h)$, including the singleton
case. Then $h\le h_0$ and throughout this interval
$E_\epsilon<\epsilon Z<F_\epsilon$ by \eqref{eq:barriers}.
Each trial straddles the vertical at $Z_0$, with
$f_w<h$ and $e_w>h_0$. Indeed $f$ is strictly to the local right
and the line ordinate at the vertical is at most $h$.

\begin{test}[Conflicting trials]\label[test]{test:slope}
In this case $.07<h\le h_0=M_f$ and
\begin{equation}\label{eq:slope}
                    f_w<h+k|f_x-Z_0|\qquad\text{everywhere}.
\end{equation}
\end{test}

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}
 \draw[ink!55,->] (0,0)--(5.16,0)node[right]{$Z$};
 \draw[ink!55,->] (0,0)--(0,3.05);
 \draw[ink,dashed] (0,2.22) node[left]{$h_0$}--(4.88,2.22);
 \draw[teal,thick] (.65,2.92)--(1.88,1.69)--(4.10,.19);
 \draw[rust,thick] (.78,.15)--(3.12,1.69)--(4.35,2.92);
 \draw[teal,densely dotted] (1.88,1.69)--(3.52,.05) (.35,2.72)--(1.88,1.69);
 \draw[rust,densely dotted] (3.12,1.69)--(1.48,.05) (4.65,2.70)--(3.12,1.69);
 \draw[densely dashed,ink!70] (1.35,2.22)--(1.35,0)node[below]{$J_+$}
 (3.65,2.22)--(3.65,0)node[below]{$-J_-$}
 (0,1.28)node[left]{$h$}--(2.495,1.28)--(2.495,0)node[below]{$Z_0$};
 \fill[ink] (2.495,1.28) circle (2pt);
 \node[teal] at (1.64,2.79) {$B_+$};
 \node[rust] at (3.37,2.79) {$B_-$};
\end{scope}
\begin{scope}[shift={(6.77,0)}]
 \draw[ink!55,->] (-.43,0)--(5.10,0)node[right]{$x$};
 \draw[ink!55,->] (2.4,-.06)node[below]{$Z'$}--(2.4,3.02);
 \draw[ink!60,dashed] (-.42,1.72)node[left]{$M_f$}--(4.9,1.72);
 \draw[teal,thick] (-.28,1.89)--(.345,1.89)--(2.4,1.06)--(4.455,1.89)--(4.79,1.89)node[right]{$g$};
 \draw[rust,very thick,->] (1.59,2.87)node[above]{$e$}--(3.22,.33)node[right]{$f$};
 \fill[ink] (2.4,1.06) circle(1.8pt)node[left]{$h'$};
 \fill[rust] (2.679,1.173) circle(2.2pt);
 \draw[ink,thin] (2.74,1.13)--(3.32,.84)node[right]{contact};
\end{scope}
\end{tikzpicture}
\caption{Schematic trial comparison. Left, the two upper envelopes
in conflict. Each line is continued from its own ruling. Right,
a regular centre just below the common height, with the graph
capped above $M_f$. A trial attaining the envelope interacts with
the open right arm on the first half. The vertical scales of the
diagrams are independent.}
\label{fig:trials}
\end{figure}

\subsection{Regular centres and two choices of cut}\label{sec:cuts}
Use a sequence of regular centres $(Z',h')$ as follows. In the
flat case approach $Z_0$ from inside \eqref{eq:open}, raising
$h_0$ by arbitrarily small positive amounts. In conflict first
lower $h$ slightly, keeping $Z_0$, then choose a small
perturbation retaining $h'<h$. Set
\begin{equation}\label{eq:cap}
 g(x)=\min(H',h'+k'|x-Z'|),\qquad
 (H',k')=\begin{cases}
 (h',0)&\text{flat},\\
 (M_f+o(1),k),\quad H'>M_f&\text{conflict}.
 \end{cases}
\end{equation}
Here the conflict ceiling approaches $M_f$ from above.
The centre has $Z'\ne0$ and is regular for orthogonal projection
of the strip. We explain which strict inequalities are retained
before applying the equal-dimension argument of \cref{sec:tools}.

The bar straddles the vertical and lies below the graph. We have
$f_w<g(f_x)$ everywhere by the raised level or \eqref{eq:slope}
and the raised cap. On the central intervals $e_w>H'$ and
\eqref{eq:central} holds. Up to trial one, whenever $e_w\le H'$,
all first abscissae through that time are strictly to the local
left of $Z'$. Indeed at level $h_0$ one can continue to a level
equality by trial one, then use $E_\epsilon$. This strict
property persists by compactness of the two ordered times,
at each interior flat choice separately, and at $Z_0$ in conflict.
The second abscissae stay strictly to the local right through
trial two. In particular there is no boundary preimage of
$(Z',h')$.

Every central ruling has one graph contact, since $w-g(x)$
decreases strictly along it by \eqref{eq:central}. A time is
\emph{successful} if this contact is on the open local right
arm. Each half has a successful trial. In the flat case preserve
all trials whose lines at the interior choice are above $h_0$
there. This suffices even if the first endpoint already lies to
the local right. In particular if the bound $J_\epsilon$ is
active at $Z_0$ and only trial two attains it, trial two succeeds.
In conflict preserve a trial attaining $h$ on each side by the
initial lowering. All requirements are open at each step, so
the regular choices exist. Points of the band over the centre
are called \emph{passes} and their common vertical line in space
the \emph{spine}. Regularity, compactness and the boundary signs
give finitely many distinct preimages, at distinct spatial
heights by embedding. Each is interior to its ruling and gives
at most one point on that ruling because $\Delta\ne0$.

On each half stop at the first equality $f_x=Z'$ or the leg
if none. This is after trial two. Search for successes from
trial one to just before the stop. Choose a \emph{late cut} in
the last successful component at or after the last successful
trial, in local time. There are only finitely many such components,
as every interior transition requires a pass. In flat use this
also as the \emph{early cut}. In conflict first make an early
choice by searching only through trial two, inclusive. Use trial
two itself if successful. Otherwise approach the terminal end of
the last successful component from within it, after the last
successful trial. At that end, possibly trial two, there is a
pass with $f_w<h'<h$, since $e_w>H'$ there. Thus the early cut
can retain $f_w<h$. This also holds at a successful trial two.
The late choice can always be at or after this early choice.

\subsection{Pages}\label{sec:pages}
Use the letters $\Mid,\Right,\Left$ for the closed pages over
the downward ray at $Z'$ from $h'$, the right arm of $g$ and
the left arm of $g$. Also use the upper page $\mathsf T$ over
the upward ray, for comparisons only. For either cut choice
call the three successive closed time intervals, or the disks
of rulings they sweep, the fans $\mathcal A,\mathcal B,\mathcal C$.
Thus $\mathcal B$ is central, and $\mathcal A$ is on the
first half with $f_x>Z'$. There $e_x\ge Z'$ implies $e_w>H'$.
Reflect on $\mathcal C$. Both joins are in open arms.

There is a continuous interior section using
$\Mid\cup\Right$ on $\mathcal A$,
$\Right\cup\Left$ on $\mathcal B$, and
$\Left\cup\Mid$ on $\mathcal C$. On $\mathcal B$ use the
unique graph contact. On $\mathcal A$ with $e_x\ge Z'$ take
the graph crossing on the right. The function $w-g(x)$ is convex
on each separate arm along a segment, so opposite strict signs
give a unique zero. For $e_x<Z'$ take the vertical contact if
its ordinate is at most $h'$. The segment from there to $F$
has no further graph contact by convexity. Otherwise take the
unique right-arm contact on that segment. These rules give
exactly one point on the two pages, varying continuously by
compactness. Reverse for $\mathcal C$. The choices agree at the
cuts and on the two copies of the bar, whose contact lies on
the open down page.

Near a pass the strip is a graph over projection. Thus the
section switches pages there, following locally the two projected
branches (by uniqueness, all nearby points in the fan on those
pages belong to it). On $\mathcal A$ the $F$ side is locally
$x>Z',w<g(x)$, with the $E$ side outside its closure. On
$\mathcal B$ they are below and above the graph. Use the reflected
rule on $\mathcal C$. This refers to interior points along the
rulings adjacent to the section and follows from the same strict
comparisons. Both descriptions agree locally at each join.
Across the bar the $E,F$ labels interchange. These side data
will be used explicitly in computing linking.

\section{The knot and the signed count}\label{sec:returns}

We first work at one regular centre. The three fans have odd
positive numbers of passes, since they traverse, respectively,
$\Mid$ to $\Right$, $\Right$ to $\Left$, and $\Left$ to $\Mid$,
switching at each pass. List their spatial heights as
\[
    A_1,\ldots,A_p,\qquad B_1,\ldots,B_q,\qquad C_1,\ldots,C_t
\]
in traversal order. In this section $p,q,t$ are counts. Give
each list alternating weights $\sigma_i=(-1)^{i-1}$, starting
anew at $+1$. Write $\sigma_x$ for the weight at a height $x$.
All heights are distinct. In a page, two successive passes of
one fan are joined by an \emph{elementary return}. The other
three arcs, called \emph{connectors}, run over the joins or
through the bar. Their pairings are
\begin{equation}\label{eq:pairs}
\begin{array}{c|ccc}
 & \text{pairs }(1,2),(3,4),\ldots&
   \text{pairs }(2,3),(4,5),\ldots&\text{connector}\\ \hline
 \Right& A_R&B_R&A_p,\ B_1\\
 \Left & B_L&C_L&B_q,\ C_1\\
 \Mid & C_D&A_D&C_t,\ A_1
\end{array}
\end{equation}
An arc together with the intervening spine segment bounds a
Jordan disk on its page. Its \emph{interval} is the open interval
of heights between its ends. Arcs in one page have noninterleaving
ends, by embedding and planar separation.

\subsection{Linking with a double push}
\begin{lem}\label[lem]{lem:link}
The absolute linking number is the absolute value of
\begin{equation}\label{eq:cyclic}
 \mathcal L=\sum_{(X,Y)=(A,B),(B,C),(C,A)}
             \sum_{x\in X,\,y\in Y}
             \sigma_x\sigma_y\sgn(x-y).
\end{equation}
\end{lem}
\begin{proof}
Moving the midline to the section by increasing maps on the
fibres is a homotopy disjoint from the boundary. On the two
local sides of this section, move the boundary along rulings
to a small positive fraction of the distance from the section
to the corresponding endpoint. The resulting double push
traverses the base twice in its positive direction and is still
disjoint from the section. This uses the actual bundle reversal.

Subtract $g(x)-h'$ from $w$, translate the centre to the origin
and reparameterize angles, putting $\Mid,\Right,\Left$ in that
cyclic order at intervals of $120^\circ$. Orient each arc by
traversal, and orient its page disk to give that boundary
orientation. The disk sum is a two-chain bounding the section,
since the oriented spine intervals form a compact cycle on a
line and cancel after subdivision.

Here is an explicit representative of the push for this
calculation. On the open arcs move through angles $\pm\delta$
for small $\delta>0$. Near each pass the section is radial in
projection, with spatial height a continuous function of radius
on each incident ray. Truncate both ends at radius $\epsilon_0>0$
and join the displaced ends by circular arcs at that radius,
one through each of the two open sectors between the original
rays, interpolating the heights. A side incoming just inside
a sector leaves just inside that sector. This exchanges the
angular signs at a switch. The odd total number of switches
produces one curve.

To check the comparison with the material push, along a page
away from a switch use the two sides of its plane. At a switch
use the two sectors of the incident pages. The side descriptions
at the end of \cref{sec:pages} put the two displacements along
the ruling in the corresponding open regions. The descriptions
agree at each join and exchange material labels at the bar.
In a sufficiently small ball at a switch, angular reparameterization
straightens the two rays to a line and takes these regions to
half-balls, preserving the spine. Elsewhere the planes already
give half-balls. The section in each such ball lies on the
separating sheets, with no remote part of the section present by
compactness and injectivity. Both pushes approach the section
uniformly, parameterizing the small circular parts over shrinking
intervals. Subdivide the double traversal in finitely many such
charts. At subdivision points off the switches join corresponding
pushes in smaller common side balls, then fill each homotopy
rectangle in its contractible open side. Thus the two curves
are homologous in the complement. This argument does not require
a differentiable section.

Only the longer circular push at a pass crosses the opposite
page. For small enough radius it meets exactly the disks there
whose intervals contain that pass height. Indeed their arcs stay
away from the spine locally at that height, since their ends
are different, and there are finitely many arcs. In coordinates
(radius, angle, spine height) a disk with oriented arc $e$ has
orientation $d_e$ times (radius, height), where $d_e$ is the
sign of terminal minus initial height, as seen along its spine
edge. At pass $x$ the long push crosses in angular direction
$-\sigma_x$. The local intersection sign is therefore
$\sigma_x d_e$ up to one overall sign. These are local degrees as in \cref{sec:tools}. Indeed
the intersections are in flat disk interiors and the pushing
arcs cross transversely in angle.

At $x\in A$ the opposite page is $\Left$. The sum of $d_e$
there over intervals containing $x$ counts oriented starts
below $x$ minus ends below $x$. It is
\[
      \sum_{y\in B,\,y<x}\sigma_y-\sum_{z\in C,\,z<x}\sigma_z .
\]
Multiply by $\sigma_x$ and cycle through the fans. The two
contributions from each pair give \eqref{eq:cyclic}.
\end{proof}

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[shift={(2,1.95)}]
 \foreach \ang/\lab in {-90/\Mid,30/\Right,150/\Left}{
 \draw[ink,very thick] (0,0)--(\ang:1.82)node[pos=1.15]{$\lab$};}
 \draw[teal,thick,->] (-79:1.60)--(-79:.73)arc(-79:19:.73)--(19:1.58);
 \draw[rust,thick] (-101:1.62)--(-101:1.04)arc(-101:-319:1.04)--(41:1.66);
 \draw[rust,thick,->] (-187:1.04) arc(-187:-237:1.04);
 \fill[rust] (150:1.04) circle (2.3pt);
 \node[teal] at (1.4,-.71) {short};
 \node[rust] at (-1.39,-.82) {long};
 \fill[ink] (0,0)circle(1.9pt);
\end{scope}
\begin{scope}[shift={(6.55,.26)}]
 \fill[pale] (0,.28).. controls (2.72,.27) and (3.01,2.70).. (0,2.70)--cycle;
 \draw[ink,->] (0,-.22)--(0,3.15)node[above]{$z$};
 \draw[ink,->] (0,.001)--(3.5,.001)node[right]{radius};
 \draw[very thick,teal,decoration={markings,mark=at position .6 with {\arrow{Stealth}}},postaction={decorate}]
 (0,.28) ..controls (2.72,.27) and (3.01,2.70).. (0,2.70);
 \draw[ink,thick,->] (0,2.23)--(0,.74);
 \node[ink,left] at (0,.28) {$z_1$}; \node[ink,left] at (0,2.70) {$z_2$};
 \node[rust] at (.22,1.42) {$\odot$};
 \node[ink] at (1.24,1.48) {$d_e=+1$};
\end{scope}
\end{tikzpicture}
\caption{Transverse view after changing the angular coordinate.
At a positive switch from $\Mid$ to $\Right$ the long part of
the double push crosses $\Left$ in decreasing angle. On the
right an elementary page arc with increasing height orients
its disk downwards along the spine.}
\label{fig:push}
\end{figure}

\subsection{Extra arcs and upper disks}
We now use the early cuts. Call an $A_D$ pair \emph{good} if
\begin{enumerate}[label=(\alph*)]
\item $e_w>g(e_x)$ throughout its closed return, and
\item at both bounding passes $e_w>h'+k'(Z'-e_x)$.
\end{enumerate}
Reflect this definition for $C_D$, reading backwards.
Every good $A_D$ pair admits an extra arc on $\Left$ with
the same two ends. In the open return $e_x<Z'<f_x$ and
the vertical contact lies below $h'$. The portion from $E$ to
that contact crosses the left arm just once by convexity.
At either end, (b) puts the whole segment from $E$ to the
pass above the uncapped line except at the pass. Thus the
extra contacts extend continuously to the passes by uniqueness.
With only (a), an additional zero could persist at the limiting
pass. These extra arcs are disjoint from each other and from
the actual $\Left$ matching by distinct ruling times. Add them
to that matching. Add the good $C_D$ copies to $\Right$.

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[scale=1.17]
 \draw[ink!60,->] (-3.32,0)--(1.55,0)node[right]{$\xi$};
 \draw[ink!60,->] (0,-.82)--(0,1.96)node[right]{$\omega$};
 \draw[teal,very thick] (-3.33,1)--(-1,1)--(0,0)--(1,1)--(1.53,1);
 \draw[teal,densely dashed] (-1,1)--(-1.91,1.91);
 \draw[rust,thick] (-3,1.50)node[above]{$e$}--(1,-.5)node[right]{$f$};
 \draw[ink,thick,dashed] (-3,1.25)--(1,-.75);
 \fill[rust] (0,0)circle(2.2pt) (-2,1)circle(2.2pt);
 \fill[ink] (0,-.25)circle(2.2pt) (-2.5,1)circle(2.2pt);
 \draw[ink!60,thin,dotted] (-2.5,1)--(-2.5,0) (-2,1)--(-2,0);
 \node[ink,below] at (-2.72,0){$-\tfrac52$};
 \node[rust,below] at (-1.96,0){$-2$};
 \node[teal] at (.88,1.33) {$g$};
\end{scope}
\begin{scope}[shift={(6.49,.38)},scale=1.18]
 \draw[ink!60,->] (-2.17,0)--(2.54,0)node[right]{$x$};
 \draw[ink!60,->] (0,-.88)node[below]{$Z'$}--(0,2.81)node[right]{$w$};
 \draw[ink!55,dashed] (-1.5,1.75)--(-1.5,2.55);
 \draw[teal,very thick] (-1.5,2.55)node[above]{$g_1$}--(1.04,-.752)node[right]{$j_1$};
 \draw[rust,very thick] (-2,2)node[left]{$e$}--(2.4,-.2)node[below]{$f$};
 \fill[ink] (-.5,1.25)circle(2.4pt);
 \draw[ink,thin] (-.5,1.25)--(-.2,1.83)node[above]{$d_x$};
 \fill[teal] (0,.60)circle(2.2pt)node[left]{$w_*$};
 \fill[rust] (0,1)circle(2.2pt)node[above right]{$w_x$};
\end{scope}
\end{tikzpicture}\par
\caption{Two projection details. Left, a local counterexample
to omitting (b). The dashed ruling has moved down by $1/4$.
Right, a schematic first-cut comparison in \cref{lem:upper}.
The vertical order at $g_{1x}$ reverses by $Z'$, producing a
unique intersection in between. The height difference $d_x$
there is measured out of the page.}
\label{fig:contacts}
\end{figure}

For example, rescale in conflict by
$(\xi,\omega)=(k'(x-Z'),w-h')/(H'-h')$, so the graph is
$\omega=\min(1,|\xi|)$. Consider the lines
$\omega=-\xi/2-t(1-t)$ on $-3\le\xi\le1$ at spatial
height $t$, for $0\le t\le1$. This is just a local family
of disjoint segments. It has a down return, and (a) holds.
But the left contacts at $\xi=-2-2t(1-t)$ tend to $-2$
at both ends, missing the passes at zero. See \cref{fig:contacts}.

\begin{defn}\label[defn]{def:upper}
Select each $A_R$ return preceding any $A_D$ return which is
not good. The end of the former may be the start of the latter.
Select $C_L$ returns by the reverse rule. The \emph{upper
condition} on a selected $A_R$ return requires
$e_x<Z'<f_x$ throughout the closed return. Its vertical
contacts then give an arc on $\mathsf T$, with interior above
$h'$ by the section rule. The open disk it bounds with the
spine must contain neither a first endpoint of either outer
fan nor a point of either early cut. Use the reflected condition
on $C_L$.
\end{defn}

Under this condition, every outer height inside the interval of
a selected pair is paired there by a whole $A_R$ or $C_L$ upper
arc. In fact start at such a pass. Its upper branch enters the
disk from the interior of the spine segment. In $\mathcal A$
continue along the open right portion for as long as $e_x<Z'$,
using $f_x>Z'$. A terminal time exists by taking the endpoint
of this open time interval, and the vertical contacts extend
continuously there. The only alternatives to a further pass are
a first endpoint on the vertical or a cut, since the bar is
down. These would be in the open disk by embedding and the
strict signs at those terminals. Nor can the branch hit the
bounding arc, since its times are distinct and the two bounding
passes have unique upper branches. Thus it ends at another
pass inside. The argument on $\mathcal C$ is the same in
reverse. These arcs inside the disk cut off subdisks. Hence
marking the selected pairs and all the enclosed upper pairs
gives disjoint or nested intervals, each containing only whole
marked pairs among the outer heights. None contains $A_p$
or $C_1$.

\subsection{Page moves preserving the knot}\label{sec:moves}

The following observation lets the framing proof control the
knot as well. Work in the straightened pages of \cref{lem:link}.
We distinguish moves of the knot from cancellations in the
already computed integer $\mathcal L$.

\begin{lem}[Page moves]\label[lem]{lem:moves}
The following operations preserve the ambient homeomorphism type
of the section.
\begin{enumerate}[label=(\roman*)]
\item If two heights consecutive in the \emph{whole} spine order
are an elementary pair of one fan, delete them. Drop their
arc on one page and splice their other two arcs on the other
incident page.
\item A collection of arcs of one page can be moved onto a
second page if their ends are distinct from the ends on the
target page and the combined matching is noninterleaving.
\end{enumerate}
\end{lem}
\begin{proof}
First give every arc from height $a_0$ to $b_0>a_0$ (in either
orientation) the form
\[
            r=T(z)=\min(z-a_0,b_0-z),\qquad a_0\le z\le b_0,
\]
in (radius, height) coordinates. Nested intervals have strictly
ordered radii over their common interior. This realization is
equivalent to the original one. In a large half-disk on each
page apply the boundary-fixed crosscut construction of
\cref{sec:tools}, recursively in the two subdisks after each
cut. This works for arbitrary simple arcs with interiors off the
spine. Extend the isotopy in a small angular neighbourhood of
the page, tapering the time to zero and keeping the angle fixed.
It extends on the spine by continuity, also for the inverse.

For (i) halve the radius of the chosen tent, permissible by the
same construction since no interval is inside. Over its open
height interval every remaining arc on \emph{any} page is absent
or has radius at least $T(z)$ by adjacency. Rotate the small
tent onto the other incident page, fixing everything else in
the knot. Explicitly add to the angle the required rotation
times $\psi(r/T(z))$, with $\psi$ continuous, supported in
$(0,1)$ and one at $1/2$. Use zero rotation elsewhere. This
is a homeomorphism, including at the ends since the affected
radii tend to zero. At each of the two old heights both incident
pieces now lie in the same page. Move the vertex slightly into
its interior by a small translation along that page, cut off by
a smooth nonnegative bump in a ball meeting only these pieces.
The translation times the bump has Lipschitz constant below one.
The resulting arc is a crosscut, so the tent convention can be
restored. This proves (i), including a splice at a connector.

For (ii) the moving tents, viewed in the common $(r,z)$
half-plane, are compact and disjoint from the target tents and
the stationary tents of the source. Choose a continuous function
there with values in $[0,1]$, one on the moving set and zero on
those two stationary sets. Cut the angle circle at the third
page. Take an increasing piecewise linear homeomorphism of the
angle interval fixing its ends and carrying the source angle to
the target angle. At each $(r,z)$ interpolate between the identity
and this homeomorphism by the chosen function. The resulting
homeomorphism of space fixes the third page even where its
tents project onto the moving ones. It realizes the move.
\end{proof}

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth,line join=round]
 \foreach \i/\title in {0/{adjacent pair},1/{rotation},2/{splice}} {
   \begin{scope}[shift={({4.35*\i},0)}]
    \draw[ink!60,thin] (0,-.15)--(0,3.55);
    \node[ink] at (0,-.48) {\title};
    \ifnum\i<2
      \draw[teal,very thick] (0,0)--(1.7,1.7)--(0,3.4);
      \draw[ink,thick] (0,.40)--(.33,.73)--(0,1.06);
      \draw[ink,thick] (0,2.34)--(.33,2.67)--(0,3);
      \fill[ink] (0,1.06)circle(1.4pt) (0,2.34)circle(1.4pt);
    \else
      \draw[teal,very thick] (0,0)--(1.7,1.7)--(0,3.4);
      \draw[ink,thick] (0,.40)--(.33,.73)--(.105,1.06);
      \draw[ink,thick] (.105,2.34)--(.33,2.67)--(0,3);
    \fi
    \fill[ink] (0,0)circle(1.4pt) (0,3.4)circle(1.4pt)
      (0,.40)circle(1.4pt) (0,3)circle(1.4pt);
    \ifnum\i=0
      \draw[rust,very thick] (0,1.06)--(-.32,1.7)--(0,2.34);
      \node[left] at (-.05,1.06) {$a_0$};
      \node[left] at (-.05,2.34) {$b_0$};
      \node[teal,font=\footnotesize] at (.86,1.7) {$r\ge T$};
    \fi
    \ifnum\i=1
      \draw[rust,densely dashed] (0,1.06)--(-.32,1.7)--(0,2.34);
      \draw[rust,very thick] (0,1.06)--(.32,1.7)--(0,2.34);
      \draw[->,ink] (-.60,1.7) to[bend left=32] (.58,1.7);
    \fi
    \ifnum\i=2
      \draw[rust,very thick] (.105,1.06)--(.32,1.7)--(.105,2.34);
      \draw[->,ink] (-.55,1.06)--(.05,1.06);
      \draw[->,ink] (-.55,2.34)--(.05,2.34);
    \fi
   \end{scope}
 }
 \foreach \i in {2.7,7.05} \draw[->,gray] (\i-.34,1.7)--(\i+.34,1.7);
\end{tikzpicture}
\caption{Deleting adjacent heights. The two incident pages are
drawn on opposite sides of the spine. The small tent can rotate
through space since all other arcs over its height interval have
at least twice its radius. The former passes then move off the
spine. The drawing is local and omits the third page.}
\label{fig:erase}
\end{figure}

\subsection{An ordered pair of obstructions}\label{sec:ordered}
For a middle return of interval $I$ use the following two
conditions, called flags.
\begin{equation}\label{eq:flags}
\begin{array}{c|cc}
  & H&G\\ \hline
 B_L& \sum_{A_i\in I}\sigma_i\ne0 & C_1\in I\\
 B_R& \sum_{C_i\in I}\sigma_i\ne0 & A_p\in I .
\end{array}
\end{equation}
On $B_L$ the $G$ condition is equivalent to $B_q\in I$
by noncrossing of the connector. Its whole open connector
then lies inside the disk, in particular the second early
cut contact. Similarly on $B_R$ use $B_1$.

The $H$ flag on $B_L$ forces an actual first endpoint of
$\mathcal A$ inside the disk. Orient the first fan disk by
(time, fraction from $E$). Its intersections with the spine
have signs a common sign times the alternating weights. Indeed
near such a pass the second coordinate can be replaced by the
increasing coordinate $x$, and the ordinate at $Z'$ crosses
$h'$ from below to above at a down-to-right switch, the reverse
at the next. This computes local degree even with merely
continuous time coordinates. Regularity gives transverse
intersections. If the open page disk contained no such endpoint,
it would miss the whole fan boundary. The second endpoints are
on the other side, the bar below the graph, and the cut has
unique graph point on the open right. No first endpoint can
lie on the disk boundary by embedding and the endpoint signs.
Thus the return loop closed on the spine would link the fan
boundary zero times. Its arc misses the fan, and its spine
segment gives precisely the signed count in \eqref{eq:flags},
a contradiction. Reflect for $B_R$.

The cancellation argument applies to diagrams independently of
the strip. Use three half-planes with common boundary, three
nonempty odd lists of distinct heights, all different across
lists, and arcs realizing \eqref{eq:pairs}. Each arc meets the
spine only at its ends, and the arcs on each page are disjoint.
They form one knot by cyclic traversal of the lists. Use
\eqref{eq:cyclic} and \eqref{eq:flags} for the number and flags.

\begin{lem}[Ordered returns]\label[lem]{lem:ordered}
Mark some $A_R,C_L$ pairs and designate some $A_D,C_D$ pairs
as good. Suppose the following conditions hold.
\begin{enumerate}[label=(\roman*)]
\item In a marked interval every outer height belongs to a marked
pair wholly inside that interval.
\item The good $A_D$ pairs can be added to the $\Left$ matching
and the good $C_D$ pairs to the $\Right$ matching, preserving
noninterleaving on each page.
\item Every $A_R$ pair before a bad $A_D$ pair is marked, where
bad means not good. Use the reverse rule on $C$, and count
precedence even at a shared end.
\end{enumerate}
Then the knot is trivial and $|\mathcal L|\le q$. If
$|\mathcal L|>1$, there is a
$B_L$ return followed by a $B_R$ return, both flagged, at least
one with flag $H$. The end of the first may be the start of
the second.
\end{lem}
\begin{proof}
Erase two heights consecutive in global height order whenever
they are also an elementary pair in a single list, with the
selection rules below. The signs of all survivors are unchanged
and the two removed terms cancel against every other list in
\eqref{eq:cyclic}. All lists remain odd and nonempty. For a
page on which the deleted pair was matched, drop the pair.
On the other incident page splice their two arcs. This preserves
noncrossing, as the splice can run just beside the empty spine
interval. A splice involving a connector just moves its end. Each
deletion preserves the knot by \cref{lem:moves}(i).

First take an innermost marked interval. It has no other outer
heights and all middle heights inside it are whole pairs on
its page by noncrossing, since the corresponding connector
cannot be inside. Erase an innermost such middle pair, or the
marked pair itself when empty. This can be repeated to remove
all marks. No new marked-page return of the outer lists is
created at this stage, and the whole-pair property persists.

In this stage keep a new down pair good precisely if both
constituents were good, splicing their extra copies too. Otherwise
drop their incident extra arcs. When a splice makes a connector
drop any extra copy there. The partial augmented matchings remain
noncrossing. A surviving bad down pair would contain an original
bad constituent. Every surviving $A_D$ has an earlier $A_R$,
which would have preceded that constituent and been marked.
The reverse argument holds for $C_D$. Thus all remaining down
pairs have extra copies. The augmented $\Left$ matching covers
all heights except $U=A_1$, and the augmented $\Right$ matching
all except $V=C_t$, now in the relabelled lists.

This already proves the assertion about the knot, for
\emph{any} remaining odd $q$. By \cref{lem:moves}(ii) move
the $A_D$ arcs onto $\Left$ and the $C_D$ arcs onto $\Right$.
The two full augmentations are exactly the required noninterleaving
conditions. The only arc left on $\Mid$ is its connector. By a
change of angle make the other two pages into a plane and $\Mid$
perpendicular to it. The connector in tent form closes a single
plane arc, so \cref{sec:tools} applies after scaling the depth.
This uses only the matchings. No physical extra arc has to survive
the preceding erasures.

For the assertion about $\mathcal L$, keep the matchings as
they were before the two page moves. Full augmentation gives
\[
 \mathcal L=\sum_{j=1}^q\sigma_j
   \big(\sgn(U-B_j)+\sgn(B_j-V)+\sgn(V-U)\big).
\]
Indeed inside each $A_D$ interval the weighted $B$ and $C$
sums agree by noncrossing on the augmented $\Left$ page.
Whole pairs cancel and the connector contributes one to both
sums if present. Similarly each $C_D$ interval has equal $A$
and $B$ sums. In \eqref{eq:cyclic} the contribution of two
opposite weights in $A$ is, up to sign, twice the difference
of the $B,C$ sums between them. Replace $A$ by $U$ alone.
This leaves the $C_D$ equalities unchanged by noncrossing on
$\Mid$, so replace $C$ by $V$ as well. Now $\sum_j\sigma_j=1$,
giving the formula. Every parenthesis has magnitude one. Thus
$|\mathcal L|\le q$, also with the original $q$ since no
erasure increases it.

Continue erasing any eligible pair until none remains, preserving
these full augmentations. When a down pair is deleted remove its
extra copy as well. If a deletion moves a free end of an
augmentation, drop the arc at the other deleted height and leave
its former mate free. This is exactly the new first or last
height in the relevant list.

Throughout, a flag on a surviving or new middle return has an
original source on a return of the same page inside its old
\emph{time} interval. For $H$, an outer deletion removes two
opposite weights of identical membership. At a middle splice,
the prefix sums of the tested outer weights at the two deleted
heights agree by adjacency. Thus equality of prefix sums at the
two ends of each old interval implies equality at the new ends.
For $G$ use the end of the tested connector in the unchanged
fan. At a middle splice membership in the new interval is the
exclusive-or of the two old memberships, since the test height
cannot be between the deleted heights. A connector splice
creates no new middle return. This proves inheritance through
both stages.

In the irreducible lists, $H$ on the left is equivalent to
$U\in I$, since all other first-fan heights are in opposite-sign
pairs with identical membership by the augmentation. On the
right use $V$. A middle return without either flag would
therefore contain only whole pairs on its augmented page,
none a connector. An innermost pair, possibly the return
itself, could still be erased, a contradiction.

In particular $|\mathcal L|>1$ still requires $q\ge3$. If every middle return had $G$, arrange
$B_1<B_q$ by reversing height order if necessary. Every left
pair straddles $B_q$, every right pair $B_1$. Inductively each
even height exceeds $B_q$ and every odd one after the first
is below $B_1$, impossible at $B_q$. At least one return thus
has $H$. Group consecutive returns in twos, left then right.
Take the group with this $H$ and any flag on its partner.
Inheritance gives the required pair.
\end{proof}

\begin{figure}[tb]
\centering\begin{tikzpicture}[x=.74cm,y=.74cm,>=Stealth,font=\small,line join=round]
 \foreach \dx/\case in {0/1,9/2}{
   \begin{scope}[xshift={\dx*.74cm}]
   \foreach \h in {0,...,4}{
    \draw[ink!22,densely dashed] (-.18,\h)--(6.33,\h);
   }
   \foreach \x/\lab in {0/\Left,2.4/\Right,4.8/\Mid}{
    \draw[ink!65] (\x,-.17)--(\x,4.17);
    \node[ink] at (\x+.32,4.56){$\lab$};
   }
   \ifnum\case=1
    \foreach \y/\v in {0/B_1,1/A_1,2/B_2,3/C_1,4/B_3} \node[left] at (-.12,\y) {$\v$};
    \def\arcs{0/0/2/teal,0/4/3/rust,2.4/1/0/rust,2.4/2/4/teal,4.8/3/1/rust}
    \def\tests{0/1/H,2.4/3/H}
    \node at (2.8,-.68) {$\mathcal L=3$};
   \else
    \foreach \y/\v in {0/B_2,1/A_1,2/B_1,3/B_3,4/C_1} \node[left] at (-.12,\y) {$\v$};
    \def\arcs{0/2/0/teal,0/3/4/rust,2.4/1/2/rust,2.4/0/3/teal,4.8/4/1/rust}
    \def\tests{0/1/H,2.4/1/G}
    \node at (2.8,-.68) {$\mathcal L=-3$};
   \fi
   \foreach \a/\b/\c/\col in \arcs {
    \draw[\col,very thick,decoration={markings,mark=at position .32 with {\arrow{Stealth[length=1.75mm]}}},postaction={decorate}]
     (\a,\b)--({\a+abs(\b-\c)/2},{(\b+\c)/2})--(\a,\c);
    \fill[\col] (\a,\b) circle (1.55pt) (\a,\c) circle(1.55pt);
   }
   \foreach \a/\b/\v in \tests {
     \node[teal!75!black,font=\footnotesize,inner sep=1pt,fill=white] at (\a+1.55,\b-.12) {$\v$};
   }
   \end{scope}
 }
\end{tikzpicture}
\caption{Two abstract diagrams. Each group repeats the same spine
on three pages. Middle returns are teal, connectors red. Both
orders require a shared pass. On the right $A_1$ is both an
opposite height for $\Left$ and the connector end for $\Right$.
Neither drawing asserts realizability by a paper band.}
\label{fig:flags}
\end{figure}

\begin{rem}
Both the connector flag and the permission to share a pass
matter. In \cref{fig:flags} take the two outer lists to be
singletons and the middle list to have three elements. The
ascending orders are $B_1,A_1,B_2,C_1,B_3$ and
$B_2,A_1,B_1,B_3,C_1$. The drawn matchings are noninterleaving
on each page. The upper and copy conditions are vacuous. In
the first case the three signed sums in \eqref{eq:cyclic} are
$1,1,1$, and only the two $H$ flags occur. In the second they
are $-3,-1,1$, and only the left $H$ and right $G$ occur.
In both cases the only two middle returns share $B_2$.

The second example extends to equality $|\mathcal L|=q$ for
every odd $q=2s+1$. Use singletons $U=0,V=s+2$ and set
$B_{2i-1}=i$, $B_{2i}=-i$ for all available indices. The
left intervals $[-i,i]$ nest away from the connector $[s+1,s+2]$.
The right intervals $[-i,i+1]$ nest around $[0,1]$. Hence
tents realize these data. Exactly the odd middle heights are
between $U,V$, giving $\mathcal L=-q$. The knot is trivial
throughout this abstract family.
\end{rem}

\subsection{Why the pair survives moving the cuts}\label{sec:shift}
Return to the early section, which represents $K$ by
\cref{sec:tools}. Under the upper condition the marks and good
pairs constructed above satisfy (i)--(iii) of \cref{lem:ordered}.
Hence $K$ is unknotted under the upper condition alone.
Now suppose $|\mathcal L|>1$ and take the two returns
given by that lemma.
Write the time order of the cuts as $r_0\le r_1<s_1\le s_0$
with subscripts zero for early and one for late. We need
\begin{equation}\label{eq:escape}
 e_x>-a\text{ on }[r_0,r_1],\qquad
 e_x<b\text{ on }[s_1,s_0].
\end{equation}
If $e_x\le-a$ on the first interval, \eqref{eq:ef} to the
initial $Q$ gives $m^2+e_w^2+z_E^2\le(m-p)^2$.
Since $p>0$, this implies $p-m\ge |e_w|$, also for $m<0$.
Use the unit support $(1,2)/\sqrt5$ on the remaining projected
chords via $X$, reflecting the descending second chord. Then
\[
 L\ge e_w+(b-e_x+4(y+d)-2e_w)/\sqrt5
  >\sqrt5+.145(1-2/\sqrt5)>9/4 .
\]
The last comparison is $4.71>2.105\sqrt5$. Reflect for the
other inequality.

An early middle left return before the first late cut lies
entirely in $[r_0,r_1]$, since the late cut is on the open
right arm. It is a down return in the late first fan. Indeed
there $f_x>Z'$ and $w-g(x)$ decreases strictly along the
ruling, so an open left contact corresponds to an open down
contact. The pass times are the same. This return is good
by \eqref{eq:central}, including at the passes. Its two arcs
on $\Left,\Mid$ have a common spine interval $I$.

We claim $I$ contains neither end of the down connector.
Join the two page disks along their spine segment and add the
ruled disk swept out between the contacts. In product
coordinates the latter is a rectangle with each end fibre
collapsed to a point. The three disks give a closed two-cycle
modulo two. All its points satisfy $-a<x\le Z'$ except that
the upper bound permits equality throughout the down disk.
For the ruled part use \eqref{eq:escape} and $f_x>Z'$.
For the left disk use $(x,z)$ as page coordinates and take
the minimum on the boundary. If $I$ contained a connector end
it would contain both, with the entire open connector inside
the down disk by noncrossing. In particular the bar would
intersect the cycle transversely at $(Z',0,0)$. This would
be its only intersection, since the bar is below the graph
and misses the ruled part by embedding. Close the bar outside
the cycle by going out at $x=-a,b$ and around at large
distance. A closed curve intersects a compact two-cycle in
$\R^3$ zero times modulo two, a contradiction. For this
elementary intersection argument one can keep a small planar
patch at the crossing fixed, approximate the other pieces by
matching triangulations away from the loop, and cone the cycle
to a generic point. The loop enters and leaves each tetrahedron
equally often modulo two.

In the late diagram the early first-fan heights other than
$A_1$ occur in whole down pairs, since the early cut lies on
the open right arm also in the late first fan. Noncrossing on
$\Mid$ puts each such pair wholly inside or outside $I$.
This excludes $H$. Starting at the last down connector end
outside $I$, follow the late last fan backwards. Each step
is a pair on $\Mid$ or $\Left$ and cannot interleave the
corresponding arc of our return. Thus all its heights lie
outside, including the early $C_1$, excluding $G$. Reflect
for right returns after the second late cut.

It follows that the ordered pair of \cref{lem:ordered} lies
in the late middle. Here the two sections agree. Reversing
if necessary, we conclude that excess linking forces a
\emph{late middle left return} containing a first endpoint
$E_a$ of the early first fan in its open page disk. Moving
outwards in that page at height $z_{E_a}$ hits the return
at an interior time $\ev x$ with abscissa strictly less
than $e_x(a)<Z'$. The order of the pair was needed to
control the opposite shift too.

\section{Excluding the obstructions}\label{sec:obstructions}

Here all the estimates refer to the original projection. No
regularity of the limiting centre is needed. We state precisely
the strict conclusions required for the sequence of regular
choices in \cref{sec:cuts}. Their finite reductions in
\cref{app:frametests} keep weak inequalities in the limit.

\subsection{A witness for each selected return}
Orient the chart to consider a selected $A_R$ return at the
early cuts. Let $\ev i$ be its ending pass. There is a time
$\ev a$ at or after $\ev i$, strictly before trial one, with one
of the following properties.
\begin{enumerate}[label=(\roman*)]
\item $e_x<Z'$ and $e_w=g(e_x)$. In the flat case $e_w=h'$.
\item In conflict the ruling passes through the spine with
$e_x<Z'<f_x$ and $H'<e_w\le h'+k(Z'-e_x)$.
Its slope in projection is in $[-k,0]$.
\end{enumerate}
Indeed, on the later bad down return take a failure of (a)
of the goodness definition if present, and continue to equality
using the strict central sign up through the cut. The endpoint
condition gives (i). Otherwise (b) must fail at a pass. Since
$e_w>g(e_x)$, the cap must be active, and the line from $e$
to the centre gives the slope in (ii). This is incompatible
with \eqref{eq:central}, so (ii) also occurs before trial one.

In (i) all first endpoints up to $\ev a$ are strictly left of
the vertical by \cref{sec:cuts}. For (ii) the analogous assertion
is the first part of the next exclusion. Thus throughout the
selected return we have a well-defined vertical contact with
ordinate $w_x\ge h'$ at moving time $\ev x$, and spatial height
$z_x$. Equality of ordinate holds only at the ends. At $\ev x$
and $\ev i$ the projected slope is between $-W$ and $k'$.
The lower bound follows from trial order, and the upper from
$f_w<h'+k'(f_x-Z')$ and the vertical contact. In (i) the same
bounds hold at $\ev a$ by $e_w\ge h'$ and the sign at $f$.

\begin{test}[Upper comparisons]\label[test]{test:upper}
For all sufficiently late regular choices, the following hold,
on both sides.
\begin{enumerate}[label=(\roman*)]
\item In case (ii) every first endpoint up to and including
$\ev a$ satisfies $e_x<Z'$.
\item For either outer fan and every $\ev X$ in it with
$e_x(X)=Z'$, the two conditions
$z_x=z_{E_X}$ and $w_x\ge e_w(X)$ cannot both hold.
\item Let a cut $\ev Y$ have a point on the upper page of
ordinate $w_*$. Write $g_1,j_1$ for its projected endpoints
in first, second order. If $w_x\ge w_*$, the moving projected
segment is strictly lower than the cut at the following
abscissae, whenever indicated.
\begin{itemize}
\item At $g_{1x}$ if $e_x\le g_{1x}\le f_x$ for the moving segment.
\item At the moving $e_x$ if $g_{1x}\le e_x$, for the first cut.
\end{itemize}
\end{enumerate}
\end{test}

\begin{lem}\label[lem]{lem:upper}
These comparisons imply the upper condition of \cref{def:upper}.
\end{lem}
\begin{proof}
A first endpoint in the open upper disk has a ray of increasing
ordinate at fixed height meeting the bounding upper arc, contrary
to (ii). For a cut point we give a winding argument. The cut
projects to a graph over abscissa since its second endpoint is
strictly on the local right. It descends in the local reading
by \eqref{eq:central}, and $w_*>h'$ since the join is open.
At every moving time with $w_x\ge w_*$, compare projected
ordinates at
\[
        \max(e_x,g_{1x})\quad\text{for the first cut},\qquad
        \min(f_x,g_{1x})\quad\text{for the second}.
\]
By (iii) the moving one is strictly lower except possibly in
the second comparison at $f_x$. There $f$ is below the graph
and the cut above it from $Z'$ towards $g_{1x}$, since its
global slope exceeds $k'$ by \eqref{eq:central}. This proves
the strict comparison also in this case. The comparison cannot
be at $Z'$ itself. By affinity there is a unique projected
intersection between there and $Z'$, allowing the latter.
Coincident lines have been excluded by the strict comparison.

On the closed set $w_x\ge w_*$ the intersection varies continuously
by uniqueness and compactness. There the difference $d_x$ of
spatial heights, moving minus cut, is nonzero by embedding,
since moving times precede trial one and both cut times. At
$w_x=w_*$ it equals the original height difference $z_x-z_*$
at the vertical. In the upper page relative to the cut point,
replace the second coordinate of $(w_x-w_*,z_x-z_*)$ by $d_x$
through linear interpolation on that closed set. Keep the rest,
including the spine interval, fixed. The two closed-set formulas
agree at equality, irrespective of how many components occur.
The homotopy misses the origin and the result avoids the
nonnegative first-coordinate ray. Thus the loop has winding
number zero about the cut point. The original Jordan disk
cannot contain it.
\end{proof}

\subsection{The last component and the middle comparison}
Suppose $|\mathcal L|>1$. By \cref{sec:shift} take an early
first endpoint at $\ev a$ and a point of a late left return
at $\ev x$ with the same spatial height and strictly smaller
abscissa. In particular $e_w(a)=g(e_x(a))$, and
$\ev a$ precedes trial one. The time $\ev x$ is central.
The order relative to the leg will be decisive.

In flat, if $\ev x$ is on the first half, write $\ev j,\ev k$
for its preceding and following passes on the return. If
$\ev k$ is before the leg, there must be a genuine stop at
or before $\ev k$. Indeed that pass follows the late cut and
is followed immediately by an open right portion. If the
pass were before the stop, this would give a later successful
component after a failure. In particular $\ev k$ follows trial
two. If $\ev k$ is on the other half, read backwards from the
second bar. The same pass is now followed in local travel by
an open local right portion of the given return. The stop is
again genuine, locally at or before that pass. Here the leg is
on the closed left return, so $Z'\ge0$. The leg is never a pass
since $Z'\ne0$.

In either case of graph, if $\ev x$ is after the leg, its
following pass gives just such a genuine stop in reverse
travel. In global order,
\begin{equation}\label{eq:turn}
        \text{leg}<\ev x<\text{following pass}
              \le\text{stop}<\text{second trial on }B .
\end{equation}
Use the first half convention for $\ev x$ at the leg. These
stops permit reflecting subarcs of the second edge in $x=Z'$.
Their existence explains why the last successful component
was used even though only an early cut enters the upper tests.

\begin{test}[Middle comparison]\label[test]{test:middle}
For sufficiently late regular choices the configuration just
described is impossible. Here one uses a graph endpoint at
$\ev a$ in the early first fan and a late middle left return
with the prescribed height and abscissa comparison. The
reflected assertion holds as well.
\end{test}

Consequently $K$ is unknotted and $|\mathcal L|\le1$. The
latter integer is odd by \eqref{eq:cyclic}
or by the framing convention, so $n(M)=1$.

\subsection{Regular limits and the endpoint}\label{sec:margin}
Fix the working strip. If a conclusion in \cref{test:upper}
or \cref{test:middle} fails arbitrarily far along its regular
sequence, keep the samples specified in \cref{app:frametests},
including any active minimizer, peak and stop. Pass to a fixed
choice among the finite cases and take convergent subsequences
of the times and incidence fractions. The weak orders, signs,
reflected chords and all comparisons used by the test persist
at the unperturbed parameters. A first hit or extremum need
not retain that status. Only the inequalities it witnesses
are used. This gives the excluded closed event. Use this
first for the earlier-abscissa assertion, then for the upper
comparisons, then for the middle comparison, obtaining all
the strict conclusions simultaneously late in the sequence.
The upper comparisons already exclude a knotted core.
In the last step, under the hypothesis of excess linking,
obtain the ordered returns \emph{before} passing to limits. The number of passes need never be bounded
uniformly.

If $\lambda<\Fcap$, choose $0<\eps<1-\lambda/\Fcap$ in
\cref{sec:rulings}. All the preceding estimates hold directly
on this one working strip. The annulus there transfers the
conclusion to the original boundary, and \cref{sec:intro} gives
the isotopy statement. Thus even without a stability argument
we have the result at $2.23607$. By \cref{lem:open} the same
proof works with a slightly larger working cap. Retaining half
the extra room for trimming proves the full first assertion of
\cref{thm:main}. It uses only the \ev{crest} archive.

\subsection{A proof without certificates at \texorpdfstring{$7/4$}{7/4}}\label{sec:hand}

A short application illustrates the page argument independently
of every finite exclusion. We use only the chart of
\cref{sec:rulings}, the topological tools, and the geometric and
combinatorial page lemmas of \cref{sec:returns}. The two edge
paths on a half are now almost straight. This makes it possible
to use a common horizontal level, dispense with the upper disks
and bound the reach of a middle return directly.

\begin{prop}\label[prop]{prop:hand}
If $\lambda\le 7/4$ then $K$ is unknotted and $n(M)=1$.
\end{prop}
\begin{proof}
Allow $L\le1.75001$ for the trim. Write $Y_*=y+d$ for the far
leg ordinate. The chart estimates give
\[
 .5535<m<.5894,\quad R(L)<1.161,\quad .55<a,b<.59,\quad
 1<Y_*<1.011,\quad 0<y<.011 .
\]
Indeed $a+b>1.1429$ and $a,b\le M(L)$, and
$Y_*^2\le R(L)^2-(1+m^2)/4$.

Read either half locally, writing $(x,e,z)$ for $E$ and
$(X,f,\zeta)$ for $F$ in this proof. Put
$D=\sqrt{a^2+Y_*^2}$, $s=u-D$, $t=v-b$.
In this proof $X$ is a scalar and $s$ is a length excess.
The diameter bound gives $D<1.161$. Both excesses are
nonnegative and satisfy
\[
 s\le L+m-\sqrt{5+m^2},\qquad
 t\le L-m-\sqrt{1+m^2}.
\]
For the first use the two first-edge chords as in
\eqref{eq:first}. For the second the remaining length is
at least $a$. The first bound increases with $m$ and the second
decreases. This gives strict upper bounds $s_0,t_0$ as follows.
We keep the two ranges separate since the excesses are
largest at opposite extremes. The last column will bound
the reach needed to enclose a point.
\[
\begin{array}{c|cc|cccc}
 &s_0&t_0&\alpha&\beta&\omega&c\\ \hline
 m\le.57&.013&.054&.11&.136&.027&.32\\
 m\ge.57&.028&.030&.15&.102&.015&.30
\end{array}
\]
At equality choose the same row for both halves. We claim
\begin{equation}\label{eq:thin}
 \left|x+a(1-e/Y_*)\right|<\alpha,\quad |z|<.13,\quad
 \sqrt{f^2+\zeta^2}<\beta .
\end{equation}
The distance of $E$ from the line of its end chord is at most
$\sqrt{s(2D+s)}/2$. Indeed the sum of the two chord lengths
through it is at least the norm of the total longitudinal
displacement and twice the distance, by triangle inequality.
The first expression in \eqref{eq:thin} is at most $D/Y_*$
times this bound. For $F$ the sum of the absolute transverse
displacements from its two ends is at least
$2\sqrt{f^2+\zeta^2}-y$, and thus
$\sqrt{f^2+\zeta^2}\le(y+\sqrt{t(2b+t)})/2$. Substitution
gives \eqref{eq:thin}.

In local time $e$ can drop by less than $.017$, and $X$ can
increase by less than $\omega$. Indeed charge a subarc its
length minus its displacement along the unit end chord for
$E$, or along the negative horizontal for $F$. These charges
are nonnegative and total $s,t$. A drop $r>0$ of $e$ costs at
least $2rY_*/D$, by comparison of the displacement with the
unit vector $(a,-Y_*,0)/D$. An increase of $X$ costs at least
twice the increase. In particular
\[
 -.017<e<Y_*+.017,\qquad -\omega<X<b+\omega.
\]

\smallhead{A horizontal section}
Take a regular centre $(Z',h')$ with $|Z'|<.001$ and
$.179<h'<.181$. Write $Z$ for its local abscissa.
Cut each half at the first occurrence of $e=.6$.
Through this time $x<-.07$ by \eqref{eq:thin}, and
\[
 (X-x)^2\ \ge\
  1-\left(\sqrt{e^2+.13^2}+.136\right)^2 .
\]
The square root on the right is less than $.615$, or
less than $.421$ where $e\le.4$. This gives $X-x>.66$
throughout by the starting sign, and $X-x>.83$ where $e\le.4$. Thus $X>Z$, since $x>-.751$
everywhere here and $x>-.51$ for $e\ge.4$. At the cut
$-x<.24+\alpha$. The ordinate at $Z$ therefore exceeds
\[
            .6-(.241+\alpha)(.6+\beta)/.66>.181
\]
in both rows. After the cut $e>.583$, and everywhere
$f\le |f|<\beta<h'$.

Use the three pages with $g=h'$ constant. On each outer
fan use the down contact when the ordinate at $Z$ is at
most $h'$, and otherwise the horizontal contact to the local
right. In the middle use the horizontal contact. The strict
signs just proved give an interior section by uniqueness and
continuity, with both joins on open arms. Each ruling projects
to a nontrivial segment, by $X-x>.66$ or $e-f>0$
respectively. No boundary point projects to the centre. The section switches at finitely many
passes by regularity. Its sides are exactly those of
\cref{sec:pages}, since the outer rulings straddle the vertical
and the second endpoints are below the level. Hence
\cref{lem:link} applies.

At any outer pass $e>h'+.017$. For $e\ge.2$ this is immediate.
Otherwise $x<-.29$, and
\[
 e-h'=(Z-x)\frac{h'-f}{X-Z}
        >.289\frac{.043}{.618}>.017 .
\]
The bound on drops proves $e>h'$ throughout every outer down
return, including its ends. Thus every such return is good.
The opposite-page copies exist and no marks are needed in
\cref{lem:ordered}. In particular the core is unknotted.

\smallhead{The reach of a return}
For excess linking there must be a middle return with flag $H$.
Reverse if necessary to take a left return. By the disk argument
following \eqref{eq:flags}, its open disk contains a first
endpoint of the first fan. Its ordinate is $h'$, so its
abscissa is less than $-.55(1-.181)+\alpha<-c$.
Going farther left at fixed spatial height must meet the return.

But on the central part of either half
\[
               -.25-\alpha<x<.161
\]
by $.583<e<Y_*+.017$ and \eqref{eq:thin}.
On the first half, the horizontal contact is a convex combination
of the two ends with first weight
\[
                \frac{h'-f}{e-f}\le\frac{.317}{.719}<.45.
\]
As $X>-.027$, the abscissa exceeds $-.21$.

On the second half read backwards. Each point of the return
there has a locally earlier or simultaneous bounding pass
on this half. At that pass
\[
 X= Z+(Z-x)\frac{h'-f}{e-h'}
   <.001+\frac{(.251+\alpha)(.181+\beta)}{.402}.
\]
Even after adding $\omega$ this is below $c$ in both rows.
Since $x<.161$, the contact abscissa in global coordinates
is greater than $-c$. This contradicts the required intersection
and proves the proposition.
\end{proof}

\section{Finding a spine for the core}\label{sec:coremetric}
For the larger core bound we start over at \cref{sec:rulings}.
This argument uses only the three spatial archives.
Read $L\le\Kcap$ for now. We want to cut out a piece of the
core near each end of the bar chart and guide it to a common
line. An outer surface on $x<0$ will be increasing in $x$, so
we must compare the first endpoints there even with second
endpoints \emph{farther left}, at the same $z$. For the middle
surface, order directly above each other will suffice. The choice
of vertical coordinate is an important part of obtaining both
comparisons.

\subsection{Separating the endpoints}
Use $r=x$ in $A$, $r=-x$ in $B$ for local abscissa, and set
$\kappa=1/10$. We write coordinates of points by subscripts,
for instance $x_E$. Begin with
\[
 h_0=\max\{w,(21w+20z)/29,(21w-20z)/29\},
 \qquad q_\pm=(5w\pm12z)/13 .
\]
These are functions of $(w,z)$ only. A \emph{support} below is one
of the affine functions in a maximum. We will sometimes need a
translated $q_+$ or $q_-$ in the maximum. All five linear forms
have unit norm and $w$ coefficient at least $5/13$. Consequently
any such maximum $h$ is convex, strictly increasing onto the
line in $w$ for fixed $z$, and $(x,w,z)\mapsto(x,h)$ is
nonexpanding. We only translate down, so $h(w,0)=w$ for $w\ge0$.

The following choice of lower and target heights anticipates
the comparisons after a pass. Use either case at their common
endpoint, consistently under reversal.
\begin{equation}\label{eq:height}
\begin{gathered}
 D_0=y+.40-.08m,\qquad
 U_0=\begin{cases}
 y+.44-.11m& -.065\le m\le .55\quad(\text{short}),\\
 y+.39 & .55\le m\le .945\quad(\text{long}),
 \end{cases}\\
 J=\begin{cases}D_0&\text{short and }|n|\ge.30,\\
 U_0&\text{otherwise}.
 \end{cases}
\end{gathered}
\end{equation}
The ranges cover by \cref{sec:rulings}, and
$y+.31<D_0\le J\le U_0<y+.85$. Use $\eps_0=.0001$.
Put
\[
 R_*=\min_{r_E\ge0}(h_0(E)-\kappa r_E),\qquad
 A_\pm=\max_A(h_0(F)\mp\kappa x_F)
\]
and define $B_\pm$ in the same way. Set
$M_*=\max(A_+,B_-,\min(A_-,B_+))$.
All extrema exist, with the leg available in the minimum.

\begin{test}[Height]\label[test]{test:height}
The following assertions hold in either reading of the chart.
\begin{enumerate}[label=(\roman*)]
\item $R_*>\max(M_*,y+.25)$ and $M_*<y+.9$.
\item If $r_E\ge0$ and $h_0(E)\le D_0+\kappa r_E$, some
$q_\sigma(E)>D_0+\kappa r_E$. For any such $E$ and sign, even
with the last inequality weak, every second endpoint $F$ with
$h_0(F)\le D_0+\kappa r_F$ satisfies
$q_\sigma(F)-\kappa r_F<q_\sigma(E)-\kappa r_E$.
\item If $R_*\le D_0$, then for any $h$ as above with up to two
downward translations, at least one of
$\max_A(h(F)+\kappa x_F),\max_B(h(F)-\kappa x_F)$ is below $D_0$.
\end{enumerate}
\end{test}
In (iii) the translations refer only to the added supports.
The reductions are in \cref{app:coretests}. One part has a
useful direct proof.

\smallhead{A height ceiling from three chords}
For every such $h$, at every second endpoint on either half,
\begin{equation}\label{eq:ceiling}
                  h(F)+\kappa |x_F|<y/2+.9 .
\end{equation}
Indeed, work in $A$. From $Q$ and from $Y$ the projected
distances in $(x,h)$ are at most $q$ and $v-q$. Apply
$w+\kappa |t|\le1.005\sqrt{t^2+w^2}$ to both displacements
towards $F$, using $|x_F|\le|x_F-b|+b$ for the first.
Thus
\[
       2(h(F)+\kappa|x_F|)\le y+1.005v+\kappa b .
\]
The remaining first edge from $X$ to $Q$ has length
$L+m-u=L+n-v\ge\sqrt{b^2+1+n^2}$. The vector
$(\kappa,.8,.6)$ has norm below $1.005$, whence
\[
 1.005v+\kappa b\le 1.005(L+n)-.8-.6n < 1.8
\]
by $L\le2.271$ and $|n|<.75$ from \cref{sec:rulings}.
Reversal proves the other half. In particular $M_*<y+.9$.

\begin{lem}\label[lem]{lem:height}
There exist $D_0\le H\le y+.9$, $\delta\in\{-\kappa,\kappa\}$
and
$h=\max(h_0,q_\sigma-\eta_\sigma:\sigma\in I)$,
$I\subset\{+,-\}$, $\eta_\sigma>0$, such that with
$W(x)=H+\delta x$,
\begin{equation}\label{eq:sep}
 h(F)<\min(W(x_F),H+\kappa r_F),\qquad
 r_E\ge0\ \Longrightarrow\ h(E)>H+\kappa r_E .
\end{equation}
Moreover
\begin{align*}
 H<J&\ \Longrightarrow\ R_*\le H+\eps_0,\\
 H>J&\ \Longrightarrow\ h=h_0,\quad M_*>H-\eps_0 .
\end{align*}
If any support is added then $H=D_0$, and for each added sign
there is a witness with $r_E\ge0$ and
$h_0(E)\le H+\kappa r_E\le q_\sigma(E)-\eta_\sigma$.
\end{lem}
\begin{proof}
First suppose $R_*>D_0$. Use $h=h_0$. If $M_*\ge J$ choose
$M_*<H<\min(R_*,M_*+\eps_0,y+.9)$. Otherwise take $H=J$
if $R_*>J$, and $\max(M_*,D_0,R_*-\eps_0)<H<R_*$ if $R_*\le J$.
In each case $M_*<H<R_*$, with the stated additional implications.
The minimum in $M_*$ ensures one choice of $\delta$ works on
both halves, since $A_+,B_-<H$.

Now $R_*\le D_0$. Take $H=D_0>M_*$. For each sign use the
compact set of first endpoints with
$r_E\ge0$, $h_0(E)\le H+\kappa r_E$, $\sigma z_E\ge0$.
Include that sign exactly when the set is nonempty. On this set
$q_\sigma(E)>H+\kappa r_E$ by (ii), as the sign maximizes
$q_\pm$. Thus
\[
 \max\big(0,\max_F(q_\sigma(F)-H-\kappa r_F)\big)
 <
 \min_{E\ \text{in the set}}(q_\sigma(E)-H-\kappa r_E)
\]
by (ii) applied at the extrema. Choose $\eta_\sigma$ between.
This proves the local assertions of \eqref{eq:sep} and gives
the witnesses. Part (iii) now gives the common sign as before.
\end{proof}

\subsection{Pass and order conditions}\label{sec:coreorder}
Call a point $O$ on a ruling a \emph{pass} if $(x_O,h(O))=(0,H)$.
The leg passes and the endpoints do not. Along a passing ruling
$h-W(x)$ is convex, zero at $O$ and negative at $F$, hence
strictly positive towards $E$ and strictly negative from $O$
to $F$. A pass on a given ruling is unique. Passing times are
compact. Let $s_*$ be the first. For a word of samples the
letters give weak chronological order, $\ev L$ marking the leg.
The sample letters $\ev a,\ev b$ are unrelated to the bar offsets.

\begin{test}[Pass comparisons]\label[test]{test:pass}
Let $O$ be a pass at $\ev i$ in $A$. Each row is impossible.
\begin{description}[leftmargin=1.8em,style=nextline]
\item[Ground, $\ev{iaL}$.] $z_{E_a}=0$ and $h(E_a)\le0$.
\item[Level, $\ev{iabL}$ or $\ev{iaLb}$.]
$x_{E_a}=x_{F_b}\le0$, $z_{E_a}=z_{F_b}$ and
$h(E_a)\le h(F_b)$.
\item[Contact, $\ev{iaL}$ or $\ev{aiL}$.]
Some $C\in[O,F_i]$ satisfies
\begin{gather*}
 x_{E_i}\ge0,\qquad x_{F_i}\le x_C\le x_{E_a}\le0,\qquad
 z_C=z_{E_a},\\
 h(E_a)\le h(C)\le H,\qquad h(F_i)\le H .
\end{gather*}
\end{description}
\end{test}

\begin{test}[Order]\label[test]{test:order}
On $A$ put $\phi_t(V)=w_V+t x_V-H$, $\phi=\phi_{5/2}$.
Suppose
\begin{equation}\label{eq:badorder}
 x_{F_b}\le x_{E_a}\le0,\qquad z_{E_a}=z_{F_b},\qquad
 h(E_a)\le h(F_b).
\end{equation}
The following three cases are excluded.
\begin{enumerate}[label=(\roman*)]
 \item $\ev{baL}$ without further conditions.
 \item $\ev{abL}$ with $2.7q_a\ge\phi(Q)$.
 \item $\ev{ajkbL}$ with $x_E\le0\le x_F$ and
 $\phi(E)\le0\le\phi(F)$ at $\ev j,\ev k$,
 $\phi(F_k)=0$, and
 $q_j=(1-\theta)q_a+\theta q_k$ for
 $\theta=2/5$ in the short case and $1/4$ in the long case.
 In the short case also require $2.7q_a\le\phi(Q)$ and
 $x_{F_a}\ge0$, $\phi(E_a)\le0\le\phi(F_a)$.
 At $\ev j$ require
 \[
 \min(\phi_t(E_j),\phi_t(F_j))\le0
 \]
 for $t=.1,.2,\ldots,2.4$ and, in the short case, also
 $t=l/200$ with $141\le l\le279$ integral.
\end{enumerate}
\end{test}

\begin{lem}\label[lem]{lem:order}
Condition \eqref{eq:badorder} is impossible for $b\le s_*$,
with $a$ arbitrary in $A$.
\end{lem}
\begin{proof}
By (i) and (ii), $a<b$ and $2.7q_a<\phi(Q)$. Since
$\sqrt{1+2.5^2}<2.7$, $\phi(F)>0$ through $a$. But $x_F\le0$
forces $\phi(F)<0$ by \eqref{eq:sep} and $w\le h$. Take
the first zero $k$ of $\phi(F)$, so $a<k<b$ and $x_F>0$
through $k$. We must have $x_E<0$ through $k$. Otherwise up
to the first zero of $x_E$, intersection with $x=0$ is unique
and continuous, going from height zero to above $H$, forcing a
pass before $b$. Thus the intersection exists through $k$ and
has $h<H$. Every $\phi_t$ there is negative. Interpolate $q$
to choose $j$ as in (iii). Affinity now gives all the disjunctions
there, and $\phi(E)<0$ at $a,j,k$ since $\phi(F)\ge0$.
This is the excluded case (iii).
\end{proof}

\subsection{Regularising without following the first pass}
Smooth $h$ by convolution with an even smooth nonnegative
probability kernel of small compact support and subtract its new
value $c_0$ at zero. The smoothed height tends uniformly to $h$,
is convex with the same lower $w$ slope and has affine minorant
$w-c_0$. Use also $x'=x+\xi z$ and vary $H$ slightly.
The inequalities \eqref{eq:sep} persist by compactness with
fixed $\delta$. So do the closed exclusions in
\cref{test:pass,test:order}, using the new coordinates and
$\phi_t=w-c_0+t x'-H_{\rm new}$. Otherwise take convergent
subsequences of the times and the fractions on rulings,
retaining all weak orders, equalities and finite disjunctions.
They would violate an original exclusion. Thus \cref{lem:order}
applies afresh since $\sqrt{1+2.5^2(1+\xi^2)}<2.7$ for small
$\xi$. No continuity of $s_*$ is asserted.

The parameters can be taken with $(x',h_{\rm new})$ regular over
$(0,H_{\rm new})$. On $z\ne0$ use the regular value argument
of \cref{sec:tools} for the map $(-x/z,h_{\rm new})$ on the
surface. At the level $-x/z=\xi$ its first differential is
$-d x'/z$, so the required rank condition is exactly the same. On $z=0$ a preimage has to
be the unique point on the leg at the specified new height, by
embedding. There $h_{\rm new}$ has nonzero derivative on the
leg. The derivative of $x+\xi z$ on the other tangent direction
can vanish for at most one $\xi$. This exceptional set has
measure zero by Fubini. The passes are now finite by compactness and include the leg
point. We again denote the coordinates by $(x,h,z)$ and the
height by $H$. This change is a smooth diffeomorphism of space
by the positive lower slope. The coordinate $x$ is still affine
and $h$ convex on each material segment that was straight in
space.

\section{Three surfaces and a knot}\label{sec:corepages}

Let $s_*\le l\le r_*$ be the first pass, the leg time and the
last pass, and denote pass points by $O_i$. The \emph{spine} is
the line $(0,H,z)$. We will find a simple proper arc of the cut
band going from the bar to $O_{s_*}$, then to $O_{r_*}$, and
back to the bar. We allow excursions backwards in ruling time.

\subsection{The outer surfaces}
On $x\le0$ we seek a smooth graph $h=p_-(x,z)$ with
$\partial_xp_-$ uniformly positive. Its upper data are all $E$
on $A$ in this half-space. Its lower data are $F$ in the same
half-space only through $s_*$. If $x_{F_{s_*}}<0$, add the
part $(O_{s_*},F_{s_*}]$ to the lower data. On this part
\begin{equation}\label{eq:rho}
 h\le H+\rho x,\qquad \rho=(H-h(F_{s_*}))/(-x_{F_{s_*}})>\kappa
\end{equation}
by convexity and \eqref{eq:sep}. Whenever a lower point has
the same $z$ and no greater $x$ than an upper point, it lies
strictly lower in $h$. This is \cref{lem:order} for the second
endpoints and Contact for the added part, where $x_{E_{s_*}}>0$.

\begin{lem}\label[lem]{lem:envelope}
There is such a graph strictly between the data, with
$p_-<H+\kappa x$ on $x<0$, and equal to $H+D_-x$ near zero
for any fixed $D_->\kappa$, taken less than $\rho$ if
\eqref{eq:rho} applies.
\end{lem}
\begin{proof}
All upper points near $x=0$ lie above $H$ by compactness and
\eqref{eq:sep}. Choose $l_0>0$ so this holds for $x\ge-2l_0$.
Truncate only the added part at $x\le-l_0$, giving compact
lower data $T$ with a uniform gap below $H+\kappa x$. Form
\[
 u(x,z)=\max_{b\in T}\{h_b-K[\pos{x_b-x}+|z_b-z|]\}.
\]
For $K>\kappa$ this nondecreasing Lipschitz function of $x$
retains the gap, since $\kappa x_b-K\pos{x_b-x}\le\kappa x$.
It dominates $T$. For $K$ large it is strictly below the upper
data. Otherwise take convergent maximizers and offending upper
points as $K\to\infty$. The unscaled penalty tends to zero,
giving a forbidden ordered pair.

Add a small positive constant, then a sufficiently small positive
multiple of $x$. This makes separation strict on both compact
sets and gives a uniform positive lower slope. If $T$ is empty,
start instead with a line of slope greater than $\kappa$ far
below the upper data. Take the maximum with $H+D_-x$ on
$[-l_0,0]$, continuing this latter line to the left with a
sufficiently large positive slope to stay below the upper data.
This restores strict separation on the omitted part by
\eqref{eq:rho}. Near zero the maximum equals the prescribed
line uniformly in $z$. Continue by the line to the right and
convolve with a small even smooth probability kernel. This
preserves the line near zero, the strict inequalities (using
uniform gaps off that strip), and the lower slope.
\end{proof}

Reflect for $p_+$ on $x\ge0$, using $r_*$. Thus $p_+$ is
decreasing, with germ $H-D_+x$, $D_+>\kappa$.
We arrange transverse intersection with the band interior on
each open side. Near the spine the band is locally a graph in
$(x,h)$ at all points of intersection, by regularity and
compactness. Elsewhere add a small multiple of a smooth function
of $x$ vanishing on a smaller closed strip about zero and positive
outside, constant sufficiently far out. Use a regular value of
the difference of heights divided by this function where positive.
All separations and derivative bounds persist. For clarity, the
scalar form of Sard used here follows in surface charts by
splitting the critical set. Where a second derivative is nonzero
the set lies locally on a smooth curve by the implicit function
theorem, and critical values on that curve have measure zero by
the one-dimensional mesh argument. Where all second derivatives
vanish the image of a square of side $l$ meeting this set has
length $o(l^2)$ uniformly on compact subsets by Taylor's formula.
A countable exhaustion suffices.

\subsection{The middle surface}
For $x<0$ take a smooth function $g$ satisfying
\[
 p_-<g<W,\qquad
 g>\text{bar and all second endpoints},\qquad
 g<\text{first endpoints on }[s_*,l],
\]
where graph comparisons are at equal $(x,z)$. These inequalities
are compatible. Indeed $W>0$ on the bar, and \eqref{eq:sep}
controls all second endpoints. Ground separates the required first
endpoints from the bar. If such an $E_a$ and an $F_b$ have the
same $(x,z)$, use Level with $i=s_*$ for $b\in B$ or
$a\le b\le l$, and the unrestricted $\ev{baL}$ for $b\le a$.
The remaining comparisons follow from the outer construction.

Use the germ $H+k_-x$, $\kappa<k_-<D_-$, valid by compactness
near zero. Elsewhere one may choose locally constant values
in the required open intervals, since a fixed admissible value
remains valid nearby by compactness of the data. Combine by a
smooth partition of unity, retaining the germ on a smaller strip.
Reflect this prescription on $x>0$ and set $g(0,z)=H$.
As above, perturb for transversality on the open sides. To retain
$p_-<g<W$ everywhere multiply the cutoff also by a smooth positive
minorant of half the smaller gap, for example the product of
the gaps divided by twice their sum. Use the reflected rule on
the right. Write $\Pi=\{h=g(x,z)\}$. On the middle time interval
the first endpoints lie above $\Pi$ and the second below. This
uses also \eqref{eq:sep} on the side $r_E\ge0$, where
$H+\kappa r_E\ge W(x_E)$.

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}
\draw[gray,->] (-2.6,.15)--(2.7,.15)node[right]{$x$};
\draw[gray,->] (0,-.45)--(0,2.85)node[above]{$h$};
\fill[pale] (-2.4,-.41)--(-.68,1.16)--(0,2.11)--(.69,1.31)--(2.37,-.23)--(2.37,.98)--(.69,1.81)--(0,2.11)--(-.68,1.74)--(-2.4,.93)--cycle;
\draw[ink,dashed] (-2.52,1.86)--(2.52,2.36)node[above]{$W$};
\draw[teal,very thick] (-2.4,-.41)--(-.68,1.16)--(0,2.11)--(.69,1.31)--(2.37,-.23);
\draw[rust,very thick] (-2.4,.93)--(-.68,1.74)--(0,2.11)--(.69,1.81)--(2.37,.98)node[right]{$g$};
\draw[teal] (-2.43,-.41)node[left]{$p_-$} (2.37,-.23)node[right]{$p_+$};
\fill[ink] (0,2.11) circle (1.6pt)node[above left]{$H$};
\draw[very thick,ink] (-2.22,.15)--(2.22,.15);
\fill[teal] (-1.786,.15)circle(1.9pt)node[below right]{$Q_-$}
 (1.955,.15)circle(1.9pt)node[below left]{$Q_+$};
\end{scope}
\begin{scope}[shift={(3.84,.02)}]
 \fill[pale] (0,0) rectangle (5.65,2.53);
 \fill[teal!18] (1.76,0) rectangle (3.92,2.53);
 \draw[ink] (0,0) rectangle (5.65,2.53);
 \draw[rust,thick] (1.76,0)--(1.76,2.53)node[above]{$s_*$}
 (3.92,0)--(3.92,2.53)node[above]{$r_*$};
 \draw[teal,dashed] (2.84,0)--(2.84,2.53)node[above]{$l$};
 \node at (.88,1.35) {$x\ge0$}; \node at (4.8,1.35) {$x\le0$};
 \node[fill=teal!18] at (2.84,1.35) {all $x$};
 \draw[->,ink] (0,-.27)--(5.65,-.27)node[below]{$t$};
 \node[above] at (0,2.53) {$0$}; \node[above] at (5.65,2.53) {$L$};
\end{scope}
\end{tikzpicture}
\caption{Schematic. Left, order of the three surfaces at $z=0$,
with one possible common affine bound $W$. Right, retained portions of the
cut strip for the intersection with $\Pi$. The signs describe
abscissae in space. The vertical extent of a box has no metric
meaning. Both sides of the fibre at $s_*$ are kept at positive
$x$, and both sides at $r_*$ at negative $x$.}
\label{fig:surfaces}
\end{figure}

\subsection{Selecting the arc}\label{sec:select}
Intersect the outer graph on $x\le0$ with the disk of rulings
$[0,s_*]$. The bar has just one transverse contact $Q_-$, since
$p_-(-a,0)<0<p_-(0,0)$ and the slope is strictly positive.
There is no endpoint contact. The only spine point is $O_{s_*}$,
and there is no other contact on this final fibre. On $x<0$
the fibre is either below $p_-$ towards $F$ or above $W$ towards
$E$, by \eqref{eq:rho}, the construction, and convexity of
$h-W$. The remaining possibility has the fibre in $x=0$.

Near $O_{s_*}$ the band is a graph in $(x,h)$. The branch of
the outer surface on the band is transverse to the fibre.
Indeed towards $F$ on the left the fibre slope at zero is at
least $\rho>D_-$, and towards $E$ on the left it is less than
$\delta\le\kappa$. The latter strict inequality follows since
$h-W$ has strictly negative derivative towards $F$ at its zero,
by convexity and its negative final value. This derivative
also handles a fibre in $x=0$. The smooth fibre separates its two time sides locally, by
the product chart of \cref{sec:rulings}. Transversality in
$(x,h)$ thus puts the open branch on exactly one side. It
must enter the earlier disk. Otherwise $O_{s_*}$ is isolated there and after removing
it we have a compact one-manifold with just one boundary point
$Q_-$. Thus a simple arc $\beta_-$ on the graph joins $Q_-$
to $O_{s_*}$, since compact one-manifolds have interval and
circle components. Obtain $\beta_+$ from $O_{r_*}$ to $Q_+$
on the positive bar by reversal.

If $s_*<r_*$ intersect $\Pi$ with the following closed subset of
the cut strip, taking the union at shared times.
\[
 \begin{array}{c|ccc}
  \text{times}&[0,s_*]&[s_*,r_*]&[r_*,L]\\ \hline
  \text{retained}&x\ge0&\text{all}&x\le0
 \end{array}
\]
This intersection is a compact one-manifold with boundary
$O_{s_*},O_{r_*}$. Here are the local checks. There is no bar
contact. No endpoint survives, by the middle comparisons and
\eqref{eq:sep} on the early positive and late negative sides.
At intermediate passes the two graph germs join to a single
arc in the local $(x,h)$ chart. Elsewhere off the spine use
transversality. The fibre at $s_*$ has no contact at negative
$x$, by the very comparisons used for the outer graph. At
positive $x$ both time sides are retained, so tangencies to
this fibre cause no boundary. At $O_{s_*}$ the negative branch
of $\Pi$ enters the earlier disk just as the outer branch does,
since every intermediate slope in $[k_-,D_-]$ is transverse
to the fibre by the same strict comparisons. This branch is
discarded. The positive branch survives
whichever time side it enters, even if tangent. Reflect at
$r_*$. The earlier and later side cuts at $x=0$ contain no
other pass. This proves the assertion.

Let $\gamma$ be the interval component joining the two boundary
points. If $s_*=r_*$, simply omit $\gamma$. We now have a proper
simple arc, since the open outer pieces are strictly below $\Pi$
and on opposite sides of the spine. Close it by the bar segment
$[Q_-,Q_+]$. Denote the resulting knot by $\mathcal K$.

\subsection{Two identifications of the knot}\label{sec:identify}
First, $\mathcal K$ is ambiently homeomorphic to the core.
In the cut strip take the proper arc, rel boundary, to linear
interpolation of its two end positions in signed ruling
coordinates. After gluing, advance the remaining connector along
the base by the shear
\[
                   (t,r)\longmapsto
       (t+\epsilon'\chi(t)\psi(r)r,r)
\]
in a signed ruling chart at the seam. Use cutoffs equal to one
near the connector, supported in the chart and away from the
band boundary. In the starting chart the connector runs from
$Q_+$ to $Q_-$, decreasing $r$. Take $\epsilon'<0$, so its base
coordinate increases. For small magnitude the shear is increasing
in $t$ at fixed $r$ and the two adjacent pieces, graphs of
affine functions of $t$ before the shear, still advance strictly.
The lifted base displacement on the loop is one period by
homotopy. Thus the result is an interior section and ambiently
homeomorphic to $K$ by \cref{sec:tools}.

Second, $\mathcal K$ is ambiently homeomorphic to a plane circle.
We will project the outer path to $(x,z)$. A spine end with
$z=0$ would project onto the bar. To avoid this, take a smooth
cutoff $\theta(x)$ equal to one at zero and supported in the
strip where all three graphs are independent of $z$. Apply
\[
                    z\longmapsto z+c\,\theta(x)h
\]
with $x,h$ unchanged. This ambient shear preserves each graph
as a set and fixes the bar. Since $H>0$, one can make both
spine ends have positive $z$. This change takes place only
after selection of the arcs.

In $(x,z)$ coordinates on each outer graph straighten its arc
to the line segment with the same ends, fixing the spine and its
bar point. Use \cref{sec:tools} with a large half-disk and the
bar point as fixed mark. The arcs are regular in the graph
coordinates by transversality, including at the bar and spine.

Here are details to keep $\Pi$ and the entire bar fixed. Off
the spine and the mark take a vertical neighbourhood of each
graph of continuous positive half-thickness less than half the
minimum of $|x|$ and the distances of the graph point to $\Pi$
and to the bar. In coordinates consisting of the base point and
normalized height in $(-1,1)$ apply the planar isotopy to the
base with time tapered to zero at the faces, retaining normalized
height. The two neighbourhoods are disjoint. The map extends
by identity at spine and mark, because the base isotopy fixes
them and the thickness tends to zero there. The same holds
for the inverse.

\begin{figure}[tb]
\centering\begin{tikzpicture}[font=\small,>=Stealth]
\foreach \shift in {0,6.5} {
\begin{scope}[xshift=\shift cm]
\draw[gray,->] (-2.55,0)--(2.65,0)node[right]{$x$};
\draw[gray,->] (0,-.29)--(0,3.1)node[above]{$z$};
\draw[very thick,ink] (-2.06,0)--(2.14,0);
\fill[ink] (-2.06,0)circle(1.6pt)node[below]{$Q_-$}
 (2.14,0)circle(1.6pt)node[below]{$Q_+$};
\end{scope}}
\draw[teal,very thick] (-2.06,0)--(0,.96) (0,2.64)--(2.14,0);
\draw[rust,thick,dashed] (0,.96)
 .. controls (2.05,1.12) and (2,1.6) .. (0,1.8)
 .. controls (-2,2) and (-1.97,2.56) .. (0,2.64);
\fill[ink] (0,.96)circle(1.65pt)node[above left]{$O_{s_*}$}
 (0,2.64)circle(1.65pt)node[right]{$O_{r_*}$};
\node[rust] at (-1.88,2.32) {$\gamma$};
\node[teal] at (-1.63,.74) {$\beta_-$};
\node[teal] at (1.94,.94) {$\beta_+$};
\begin{scope}[xshift=6.5cm]
\draw[teal,very thick] (-2.06,0)--(0,1.8)--(2.14,0);
\fill[ink] (0,1.8)circle(1.65pt)node[above right]{$O_{s_*}=O_{r_*}$};
\node[teal] at (-1.58,1.08) {$\beta_-$};
\node[teal] at (1.66,1.08) {$\beta_+$};
\end{scope}
\end{tikzpicture}
\caption{Projection after the shear and straightening, schematically.
The bar and the two solid outer arcs project to a simple path
(left) or a triangle (right). The spine ends are above the
projected bar. On the left, crossings with the dashed middle arc
are allowed. After subtracting $g$, the open solid path is below
the plane containing that arc.}
\label{fig:path}
\end{figure}

Subtract $g(x,z)$ from $h$. The transformed outer pieces and
bar form a path below the plane apart from the spine ends.
Its projection to $(x,z)$ is injective apart from the identified
ends in the single-pass case, by strict positivity of $z$ off
the bar and the opposite signs of
$x$ on the open outer arcs. See \cref{fig:path}. In the single-pass
case extend the continuous height from the simple projected loop
to the plane (in Schoenflies coordinates interpolate to zero
towards the centre and the exterior). Subtracting the extension
gives a plane loop.

Otherwise the remaining arc $\gamma$ lies in the plane and its
ends are distinct. It is regular in the two open sides, and
at its finitely many spine points it is a graph over $x$ on
each incident side by regularity of the projection. Straighten the projected path to a segment
by a planar homeomorphism applied at all heights. Regard depth
below the plane as positive. On each vertical line at longitudinal
coordinate along the segment change depth by an increasing
homeomorphism taking the depth on the path to a triangular tent
of maximum one, by linear interpolation from zero and translation
thereafter. Outside that coordinate interval take the identity.
Displacements in both directions tend uniformly to zero at the
ends. The closing
construction of \cref{sec:tools} takes the result to a plane
triangle, even if the two original projections crossed. The
smooth conclusion follows as before.

All spatial tests use the cap $\Kcap$ only in the final
strict arithmetic comparison. The other domain estimates hold
through $2.271$. Since there are finitely many strict comparisons,
they still hold with the cap increased by some positive amount
below $2.271-\Kcap$. We can keep half this increase and choose
the trim within the other half. This proves the second assertion
of \cref{thm:main}, with positive slack.

\section{Exact finite exclusions}\label{sec:certificates}

An event specifies a finite list of sampled rulings and an unwanted
comparison. Our only use of optimization is to find candidate
certificates for outer approximations to such events. Here we
prove the verification rules. The appendices supply the
event-specific inequalities. The supplementary \ev{catalogue.py}
constructs the cases independently of the archive contents.
Every real configuration at issue must enter an event and
survive at least one child at each subdivision. We never infer
existence of a strip from feasibility of a sampled system.

\subsection{Common rows}
Write $t\succeq v$ for $t\ge\norm v$. In every chart take
$L,a,b,y,d,m,n,u,v$ as scalar variables. Use \eqref{eq:chart}
by substitution, $a,b,y\ge0$, $n=m+v-u$,
$a+b\succeq(1,m)$, $d\succeq(1,n)$, \eqref{eq:leg}, and
\[
 (a,y+d),\ (b,y+d)\quad\text{of norm at most}\quad
 \tfrac12\big(L+(l_0+l_1-L)/(l_0l_1)\big).
\]
Here $l_0=1.73$ and $l_1=\Fcap$ for framing, $2.271$ for the
core. This is the secant of $R(L)$ in \eqref{eq:diam}.
Impose the following range and upper rows, valid by convexity
of $\sqrt{1+m^2}$ and squaring at both ends.
\begin{center}
\begin{tabular}{lll}
\toprule
 & $m$ & upper bound for $a+b$\\\midrule
Framing&$[m_0,m_1]$&$1.000001+.381966m$\\
Core, short&$[-.065,.55]$&$1.018+.23m$\\
Core, long&$[.55,.945]$&$.82+.59m$\\
\bottomrule
\end{tabular}
\end{center}
For every additional sample take its two spatial endpoint
coordinates and its two travelled lengths as variables. The
slope is the affine form $m+q-p$. For consecutive stations
including the bar copies and leg use the two arclength increments
as upper bounds on the two chord norms. The spatial core
tests and the six initial \emph{raw} framing tests use signed
$z$. In the remaining \emph{folded} framing tests replace each
endpoint $z$ by its absolute value, a contraction for chord
bounds. No equality of signed heights is inferred in reverse.

\subsection{Subdivisions}\label{sec:subdivision}
We describe all common types. An archive can omit a strengthening
at any node. The direction of a vector means a closed cone of
rays, including the zero vector wherever a subsegment can vanish.

\smallhead{Upper chords}
For any requested mixed or opposite-lift chord use
\eqref{eq:ef} or \eqref{eq:opp}. For the argument $\xi$ inside
$\sqrt{1+\xi^2}$ use a secant on a bisected interval, rounding
both end values upwards by taking the grid floor plus one unit
on $2^{-28}\Z$. Start with $[-B,B]$ and split at zero, using
$B=4,m_1,.945$ in raw, folded and core tests respectively.
Raw arguments are in range by $L+|m|<4$. In the other two
cases also impose the global diameter $D_*$ or $1.375$.
At an original outer endpoint omit the guard there, extending
the secant to infinity. The rounded endpoint value is at least
the diameter bound and at least the other end value, checked
by rational arithmetic, so this covers the tail. The special
path-length rows in the appendices use the same upper bound
for the length of a single ruling.

\smallhead{Spatial direction}
A nonzero ruling difference $D$ is a positive multiple of a
point on the surface of $[-1,1]^3$. Use all six faces, permuting
coordinates cyclically and changing the sign of the first as
needed. Subdivide the two free coordinates by bisecting a
longer interval. For each rectangle impose the four homogeneous
linear bounds on coordinates relative to the first, also on
any recorded parts of the same ruling. Take its centre vector
$V$ and the minimum $t$ of the four numbers $V\cdot v/|v|$
at its vertices $v$, rounded down on $2^{-28}\Z$. The program
checks nonnegative numerators. Then $V\cdot D\ge t|D|$ by
nonnegative combination and triangle inequality. Impose
$V\cdot D\succeq t(1,s)$. This uses the true ruling length,
without relaxing its lower bound in the wrong direction.

\smallhead{Planar direction}
Use the indicated closed sector on each displacement. A through
incidence at one or two specified projected points imposes the
same sector on all successive displacements in order. Sectors
are imposed by determinant signs on the two rays. Split a full
circle into quadrants, the lower half-plane at the down ray,
and smaller sectors at the sum of the two boundary vectors
normalized in $\ell^1$. Homogeneity allows reducing to integer
rays. New angles inside a proper sector are checked by positive
determinants.

For a folded ruling set $\delta=|z_E|+|z_F|$. Start its
elevation interval at $[0,2]$ by \eqref{eq:elevation}, bisecting
when requested and keeping both guards. On a sector take a
normal $V$ midway between the boundary vectors after dividing
each by its length rounded down to the grid $2^{-10}\Z$.
Compute the projection weight $t$ as above at the two rays.
For the full lower half-plane use $V=0,t=0$. Thus
$V\cdot\Delta\ge t|\Delta|$. On an elevation cell $[l,r]$
with $r\le1$, take $g_*(\delta)$ the secant of
$\sqrt{1-\delta^2}$ with both endpoint values rounded down
to $2^{-28}\Z$. Concavity and $|z_F-z_E|\le\delta$ in the
original coordinates give
\[
           V\cdot\Delta\succeq t(g_*(\delta),s).
\]
If $r>1$, use $V\cdot\Delta+t\delta\succeq t(1,s)$ by
$|\Delta|+\delta\ge |D|$. This last rule is needed since
\eqref{eq:elevation} does not bound $\delta$ by one.

\subsection{The arithmetic certificate}
Each leaf is a list of rational affine equalities,
nonnegativities and norm constraints. Its witness is an ordered
integer vector, with one entry per scalar row including each
coordinate of a cone. Check that equality weights are integers,
inequality weights nonnegative, and for each cone the dual
head $u$ is nonnegative with $u^2\ge\sum v_i^2$ for its tail
$(v_i)$. Thus the weighted sum is nonnegative on any feasible
point by Cauchy--Schwarz. Collect it as
\[
                     b+kL+\sum_j a_j x_j .
\]
All variables $x_j$ in an actual event can be chosen of
magnitude at most five as detailed in the appendices. After
clearing denominators by a common positive multiple it suffices
to check
\begin{equation}\label{eq:dual}
                b+5\sum_j|a_j|+\max(k,0)C<0
\end{equation}
at the relevant cap $C$. This is an integer test after
multiplication by its denominator. It allows imperfect
cancellation and either sign of $k$, and excludes even equality
at the cap. For $k>0$ the certified lower bound is
$-(b+5\sum_j|a_j|)/k$.

\begin{table}[tb]
\centering
\begin{tabular}{lrrrr}
\toprule
Archive&Events&Splits&Leaves&Scalar rows\\\midrule
\ev{bridge}&22&9\,337&12\,211&1\,071\,857\\
\ev{ridge}&20&5\,258&7\,228&935\,002\\
\ev{pages}&28&140\,298&167\,471&29\,656\,692\\
\ev{crest}&1\,369&90\,165&91\,578&44\,926\,165\\\midrule
Total&1\,439&245\,058&278\,488&76\,589\,716\\
\bottomrule
\end{tabular}
\caption{Replayed tests. Rows are counted with multiplicity at
the leaves. Some splits have more than two children.}
\label{tab:tests}
\end{table}

\smallhead{Coverage and results}
Process the independent event list in order. For each event start
with a stack containing its initial domain. Pop one domain for
each record. A split pushes every child in reverse of the
prescribed order, with the arity determined by the type and
current domain. A leaf discharges that domain only by the
preceding test, checking the exact vector length. The union
of pending domains and those already excluded covers the
initial domain by induction. Accept only an empty stack for
each event and end of file after the last. In addition check
archive digests and the counts of \cref{tab:tests}.
All these checks pass. Details of replay and the scope of
the formal checks appear in \cref{app:implementation}.

\subsection{Stability at the framing endpoint}
\begin{lem}\label[lem]{lem:open}
All framing tests remain valid if the working cap $\Fcap$ is
increased sufficiently little, with the same words, subdivisions
in the same relative positions, and the same dual vectors.
\end{lem}
\begin{proof}
Write $C$ for the moving cap. Keep all discrete choices and
all rounded constants fixed. Move $m_0,m_1,D_*$ by their
formulas in \cref{sec:framing}, and use $C$ as right endpoint
in the diameter secant. We check the effects on the estimates.
\begin{enumerate}[label=(\roman*)]
\item The scalar restrictions are strict. In particular
$2C<4.475$, $C<9/4$, $2C<3\pi/2$,
$D_*^2-1/4<(5/4)^2$, $D_*^2<1.13^2+.75^2$ and
$C^2-3<4N^2$ hold at $\Fcap$. The affine upper bound on
$a+b$ is strictly above $\sqrt{1+m^2}$ at $m_0,m_1$,
by squaring. Thus the same bound works nearby. The auxiliary
bounds by five have room by \cref{app:frametests}.
\item The folded chord intervals move with $m_1$.
Each rounded upper square root strictly exceeds the true
endpoint value, even at a grid point. There are only finitely
many. The fixed values therefore still work, including at
the omitted guards, since $\sqrt{1+m_1^2}=D_*$. The secant
coefficients vary continuously. The remaining directions,
elevation cells and fraction cells stay fixed. Use the moving
$D_*$ for the distance bounds.
\item In \cref{app:travel} move the denominator $D_*$ and
the overlap allowance involving $m_1$ in the axis estimates.
The tangents for \eqref{eq:up} with $\beta<1$ pass the
right endpoint test strictly. This and the strict scalar
comparisons above are checked in \ev{angles.py} and
\ev{angular\_review.py}. Hence those
same tangents remain valid. For $\beta=1$ the difference is
identically zero. The trial and arrival supports are independent
of $C$.
\end{enumerate}
Consequently at each leaf all rational affine rows admit
continuous real continuations with unchanged cone layout.
Apply \eqref{eq:dual} before denominator clearing. Its left
side is continuous even at a sign change of a coefficient.
All tests are strict at $\Fcap$, so one increase works for
the entire finite list. This argument concerns the estimates
for a possible event. No continuity of the occurrence or time
of an event is needed.
\end{proof}

\begin{rem}\label[rem]{rem:floor}
The least of the positive-slope bounds in the three spatial
archives, using the allowance five, is
\[
 C_*=\frac{249163194774392971381232116339379701519021}
 {109763514486196375559604195463004160000000}
 >2.2700001538828 .
\]
There is just one equality, at leaf 295 (numbering from zero)
of \ev{short:tilt\_joint:aLb} in \ev{bridge}. In that sum
the coefficient of $y$ is strictly positive. Both assertions
are checked by \ev{verify.py}. Using $y<3/8$ instead of $y\le5$
makes the upper bound for that sum strictly negative even at
$C_*$. Thus the finite-slack argument at the end of
\cref{sec:identify} also works starting at $C_*<2.271$.
The least \ev{crest} ratio alone does not give
a larger framing bound, as its systems themselves use constants
depending on $\Fcap$.
\end{rem}

\section{Further questions}

The two arguments constrain different features of a band.
The core proof has freedom to choose an arc in a disk, even one
which crosses some generators more than once. The linking proof
uses the order of \emph{every} generator, but permits complicated
nesting on a page. The cancellation argument achieves both conclusions with
one choice of section. It remains to find a similarly flexible
way to control the framing when the arc turns back across the
rulings.

A second question is whether there is a direct length inequality
for the ordered returns. At present we estimate the expense of
reaching a particular direction and that of visiting particular
points, then impose both estimates on the same pair of clocks.
The unit spacelike difference of two paths with parallel null
velocities is much more restrictive than these separate estimates.
Understanding its exact cost between prescribed endpoint data
could reduce the number of samples needed. In particular the
bounds here leave open the optimal lower bound even for three
half-twists and unknotted centre line.

\smallhead{Provenance and assistance}
The proposed estimates, proof methods and certificates arose in
an AI-assisted investigation under human direction, including
work with Claude and Astra (OpenAI Codex). This included discovery,
search software, construction of the certificates and initial
proofs. A subsequent Codex session reconstructed and revised the
arguments, developed the joint knot and linking proof and the
direct estimates at $7/4$, wrote a separate verifier, extended the Lean proofs, conducted a literature
search and drafted the text, diagrams and supplements. The numerical checks reuse the original witness data.
The reconstruction and tests are internal checks of the research
and do not constitute independent human review.

\appendix
\crefalias{section}{appendix}
\crefalias{subsection}{appendix}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}
\section{Travel estimates for the framing tests}\label{app:travel}

Use the notation of \cref{sec:framing}. Denote local travel from
the bar by $\tau=p+q$ in the first half and $\tau=2L-p-q$
in the second. The remaining travel is $T=\epsilon(u+v-p-q)$.
The constants below are minorants or allowances, with the
directions of rounding specified. Set $c_0=1.570787$.

\subsection{End corrections and a change of clock}
The estimate \eqref{eq:ramps} holds after any fixed future
Lorentz change of coordinates on the two lifted paths. Indeed
their velocities are nonnegative multiples of the same vector
$(1,U)$ of square zero. The transformed vector is future null
and its time component bounded above and away from zero on the
compact sphere of $U$. Divide by this component, using as clock
the sum of the two new times. The ruling difference still has
square one. Its spatial derivative is the new slope derivative
times the new unit direction of motion. Orthogonality of
$(s,D)$ to $(1,U)$ also persists, proving the transformed
\eqref{eq:sphere}. The transformed paths need not come from a
closed band.

For $b_*=e_w-f_w\ge0$ use the \emph{descending} row
$T\ge c_0(1-b_*)$. The true angle to the leg is
$\arccos(b_*/\sqrt{1+s^2})$, and concavity of $\arccos$ on
$[0,1]$ gives the bound for $b_*\le1$. For the specified
positions called \emph{axis samples}, take all three cases
\begin{equation}\label{eq:axes}
\begin{array}{c|c|l}
 &\text{range}&\text{lower bound on }T\\ \hline
 \ev{up}&b_*\le0&c_0-b_*/D_*\\
 \ev{shallow}&0\le b_*\le1/2&c_0-1.0472b_*\\
 \ev{down}&b_*\ge1/2&2.09439(1-b_*)
\end{array}
\end{equation}
by $\arcsin t\ge t$ for $t\ge0$ and the two chords of
$\arccos$ separated at $1/2$. In the first two rows impose
also the lower bound obtained by adding $G(|s|)+G(|n|)$
and subtracting, respectively, zero or
$(m_1+N-1.04718)^3/12$.
Indeed when the angle is at least $\pi/2$ the ramps
cannot overlap. If $T\le r+t$ in \eqref{eq:ramps}, then
\[
 \theta\le\arctan r+\arctan t-2\arctan((r+t-T)/2)<\pi/2
\]
since both end magnitudes are below one. This handles up
and gives each whole half the bound $c_0+G(|m|)+G(|n|)$.
For shallow the uncorrected bound exceeds $1.04718$.
Now use $G(x)\le x^3/3$ in the overlap term.

There are two improvements in the up case. With $x=|s|$ and
$0<\beta\le1$ we have
\begin{equation}\label{eq:up}
 T\ge c_0-\beta b_*+G(|n|)+
        G(x)-G\left(\sqrt{\max(0,\beta^2(1+x^2)-1)}\right).
\end{equation}
Indeed minimize $\arcsin t-\beta\sqrt{1+x^2}\,t$ on $[0,1]$.
The last difference agrees with $G$ until the root becomes
positive and is concave thereafter, since its derivative there is
$(1-\beta^2)x/(x+\sqrt{\beta^2(1+x^2)-1})$. Thus a tangent
to $G$ in the first part works on the whole interval if it
passes the test at $m_1$.

For the second improvement put $r=-b_*$ and
$Y=\epsilon(2y+d-e_w-f_w)$, the increment of the sum of
ordinates from earlier to later, in global order. Then
\begin{equation}\label{eq:upcone}
                   T-r\ge \norm{(c_0,Y-s)} .
\end{equation}
First we show $T\ge\pi/2+r$ for $r\ge-|s|$. For $r\le0$
use the angle bound $\pi/2-\arctan |r|$. For $r\ge0$ the
time must exceed $|s|$, since otherwise integration of
\eqref{eq:sphere} using the ramp from the sample gives angle
at most $\arctan |s|<\pi/2$. We thus gain $G(|s|)$ on the
angle, which proves the bound by the minimization above with
$\beta=1$. Boost along $w$ with velocity $v_0$, $|v_0|<1$.
The leg still points down, and the signs of $r\pm s$ are
invariant since they are multiplied by positive factors. The
range $r\ge-|s|$ is therefore preserved. Applying the bound
in that frame gives
\[
 T-v_0Y\ge c_0\sqrt{1-v_0^2}+r-v_0s .
\]
Maximizing gives \eqref{eq:upcone}. In particular $s$ here is
the global signed slope, including on the second half.

\subsection{Reaching a plane of directions}
The clock needed to reach a trial can be estimated even when
the speed changes sign many times. We give a form that also
works at a free sample beyond the trial.

\begin{lem}[Arrival]\label[lem]{lem:arrival}
Take a spatial unit vector $g$ and an interval containing a
ruling with $g\cdot D=0$. Write $t$ for its clock duration,
$C$ for the increment of $E+F$ and $C_\perp$ for the component
orthogonal to $g$. For each end of the interval put
\[
 x=|s|,\quad R_x=\sqrt{1+x^2},\quad b=|g\cdot D|/R_x,\quad
 r=\sqrt{1-b^2}.
\]
For $0\le\nu<1$ set $k_\nu=\sqrt{1-\nu^2}$ and
$A=x+\nu rR_x$. Define
\[
 \Psi_\nu(b,x)=
 \begin{cases}
 k_\nu\left(\arctan\dfrac{k_\nu bR_x}{rR_x+\nu x}
                   +G(A/k_\nu)\right)& A< k_\nu bR_x,\\[4pt]
 k_\nu bR_x & A\ge k_\nu bR_x .
 \end{cases}
\]
Use $\pi/2$ at a zero denominator in the first line. Then
\[
             t\ge\nu|C_\perp|+\sum_{\rm ends}\Psi_\nu(b,x).
\]
For fixed $b,\nu$ the function of $x\ge0$ is convex and
dominates $k_\nu bR_x$.
\end{lem}
\begin{proof}
In any frame, with endpoint slope magnitude $z$ and
$a=|g\cdot D|$, travel from the endpoint to a zero costs at
least $a$ since $|D'|\le1$. The spherical angle to the zero
set is at least $\arcsin(a/\sqrt{1+z^2})$, the distance
to the corresponding great circle. If $z\le a$ there is time
for the full ramp from that end, giving the stronger bound
\[
        f(a,z)=\arcsin(a/\sqrt{1+z^2})+G(z).
\]
It decreases weakly to $a$ at $z=a$, since its interior
$z$ derivative on the physical domain is
\[
 \frac{z}{1+z^2}\left(z-\frac a{\sqrt{1+z^2-a^2}}\right)\le0 .
\]
The formula extends to the lower edge of the physical domain
by continuity. Boost with velocity of magnitude $\nu$ along $C_\perp$,
using any transverse direction if zero. Travel becomes
$(t-\nu|C_\perp|)/k_\nu$. The component along $g$ is unchanged
and the new slope magnitude is at most $A/k_\nu$. If that
bound is less than $a=bR_x$, substitute it in $f$. The identity
\[
         k_\nu^2+A^2-k_\nu^2 b^2R_x^2=(rR_x+\nu x)^2
\]
gives the arctangent. Otherwise use just $a$. Add the estimates
on either side of the same zero.

The first branch applies on an initial interval, possibly
empty, since $x/R_x<k_\nu b-\nu r$. The derivative of the
angle in parentheses is $-k_\nu b\nu/(R_x(k_\nu^2+A^2))$,
nondecreasing, and $G(A/k_\nu)$ is convex by composition.
The second branch is convex. They match with equal derivatives
by $f(a,a)=a$ and $f_z(a,a)=0$ at the transition. In the
first branch the derivative of $\Psi_\nu$ is
\[
    \frac{A^2(1+\nu r x/R_x)-k_\nu^2 b\nu/R_x}{k_\nu^2+A^2}.
\]
\end{proof}

Apply the lemma with $g=(\epsilon c,1,0)/\sqrt{1+c^2}$
for a trial of parameter $c$. At bar and leg respectively
$b=c/\sqrt{1+c^2},1/\sqrt{1+c^2}$. For the two intervals
bar to sample, sample to leg, the transverse norm is the norm of
$(X/\sqrt{1+c^2},z_E+z_F)$, with the two choices
\begin{align*}
 X&=\epsilon(e_x+f_x+a-b)-c(e_w+f_w),\\
 X&=\epsilon(e_x+f_x)-c(e_w+f_w-2y-d)
\end{align*}
where $a,b$ now denote the offsets. For magnitudes in place
of signed spatial heights use $|z_F|-|z_E|$ in the second
coordinate. This weakens the bound by reverse triangle
inequality. In a free arrival beyond the trial, on the interval
from the bar, use the additional endpoint cost
$k_\nu|c\epsilon\Delta_x+\Delta_w|/\sqrt{1+c^2}$. A trial
itself has zero such cost.

\subsection{Exact choices of minorants}\label{app:constants}
The following details specify the finite families used in
\ev{angles.py} and \ev{framing.py}. A tangent to $G$ at $t$
uses slope $t^2/(1+t^2)$ and replaces $\arctan t$ in its value
by the 17-term alternating upper sum. All arguments here are
in $[0,1]$. For other arctangents on nonnegative arguments use
two reductions $x\mapsto x/(1+\sqrt{1+x^2})$ with outward
rounding on the $10^{-20}$ grid for the roots, then four times
the alternating sums of 20 and 21 terms for lower and upper
bounds. This also brackets $\pi/2=2\arctan1$. Every root
bracket used in this paper is obtained from adjacent grid
points by integer square root.
\begin{itemize}
\item For each axis sample in up or shallow, use nonnegative
variables for $G(|s|),G(|n|)$ constrained below by tangents
on both signs at $.1,.2,\ldots,.7$ for the first and through
$.6$ for the second. They can take their true values.
For the whole halves use pairs of tangent points
$(.4,.15),(.65,.35)$ at $m,\pm n$.
\item In \eqref{eq:up} take the zero line when $\beta=1$.
For the other values take $t=i/20$ on both signs of $s$ with
$2\le i\le j$, where
\[
\begin{array}{c|rrrrrrrrr}
1000\beta &800&840&870&900&920&940&960&975&990\\
j&13&10&9&7&6&5&4&3&2 .
\end{array}
\]
Verify $\beta^2(1+t^2)\le1$ and the endpoint comparison at
$m_1$, rounding the final square root in \eqref{eq:up} upwards
on the $10^{-18}$ grid. Use a lower bound on $G(m_1)$ and
an upper bound on the subtracted value.
\item On both whole halves use \eqref{eq:whole} with
$(c,\sigma)=u_i$, $(k,r)=u_j$,
\[
 u_i=\frac{(1024^2-i^2,2048i)}{1024^2+i^2},
 \qquad (i,j)=(403,-93),(586,-268).
\]
Both have $|r|\le1/2$. Roots in \eqref{eq:whole} are below
$1.5(\Fcap+m_1)<5$ by the chord bounds.
\item At trial $W,R$ respectively the ordinary angle lower
bounds from the bar and to the leg are $(.89605,.67474)$ and
$(1.07524,.49555)$ by dot products and the estimates of
$\arctan c,\arctan(1/c)$. From the bar add tangents to $G$
at $.3,.5,.7$. Indeed $\nu=0$ gives the first branch of
\cref{lem:arrival} because $|m|<c$, even if the ordinary angle
alone is less than $|m|$.
\item For arrival use tangents at $t$ with
$(5\nu,5t)=(1,2),(2,2)$ from the bar, and, at a trial,
$\{0,1,2\}\times\{1,2\}$ from the leg, omitting negative
leg slopes. A free arrival from the bar uses also
$\{0\}\times\{1,2,3\}$.
Bracket the roots $k_\nu,1/\sqrt{1+c^2},R_t$ on the
$10^{-18}$ grid. If the first branch is certified by disjoint
intervals, bound its value below and derivative above and
below by interval operations, checking all four endpoints
for the signed quotient. Subtract $t$ times the upper
derivative from the lower value for the intercept. Otherwise
use the tangent to $k_\nu b R_x$, valid across both branches.
Round the intercept, lower slope, $k_\nu$ and the reciprocal
length $1/\sqrt{1+c^2}$ down on the $10^{-8}$ grid.
\end{itemize}
In every bar row the linear minorant is first valid on $|m|$.
Only after rounding there, with the resulting slope checked
nonnegative, do we weaken by substituting signed $m$. Rounding
a slope down directly at negative $m$ would not be justified.
At the leg use both $\pm n$ for the retained nonnegative slopes.

\section{Dictionary for the framing exclusions}\label{app:frametests}
This appendix specifies the geometric inputs to \ev{framing.py}.
The four fields in a label are the event, word, mode and axis
case. In a word $\ev L$ is the leg, and $\ev A,\ev B$ are
trials one and two on the first half. The corresponding letters
on the second half are $\ev G,\ev J$, in that \emph{local}
order. Thus the full trial word in global order is $\ev{ABLJG}$.
The extra letters $\ev K,\ev D$ also denote trial one on the
first half, with different line conditions below. Allow weak
orders throughout. All reflected events use \eqref{eq:reverse}
before testing.

A \emph{trial row} for parameter $c$ imposes direction
$(1,-c)$ in local coordinates, using zero determinant and
nonnegative dot product. Apply the ordinary and boosted trial
bounds of \cref{app:constants}. In folded tests use also the
small enclosing sector from slope $-c-.001$ to $-c+.001$.
A free \emph{arrival of $c$} uses the bar-to-sample estimates
whenever that trial is locally earlier. All folded tests and
raw \ev{steep} use the whole-half corrections and both whole-half
boosts. Write $V_c=(1,-c)$, $I=(1,0)$, $N_*=(0,1)$ and
$\mathcal H$ for the closed lower half-plane. Brackets between
rays denote the counterclockwise sector, read locally unless
otherwise indicated. \emph{Through} a point means requiring all
successive projected parts in the same sector, as in
\cref{sec:subdivision}.

\subsection{Central signs and positions}
The six raw events reflect all $z$ coordinates together to
give $z_F\ge z_E$ at the first extra sample.
\begin{itemize}
\item \ev{high}, $\ev{xL}$, takes $f_w(x)\ge.63$ and all three
axis cases \eqref{eq:axes} there. Orient the offending half first.
These three tests also check the bound proved directly in
\cref{sec:framing}.
\item \ev{post}, $\ev{AxL}$, takes just the directed equality
and dot sign at $\ev A$, and $e_w(x)\le.145$.
\item After \ev{dip} below, a failure of steepness gives
$\ev{steep}$, $\ev{AxL}$, with
$0\le b_*=e_w-f_w\le \pm k\Delta_x$ and $e_w\ge.145$ at $\ev x$.
Try both signs. The cosine to the leg is at most
$k/\sqrt{1+k^2}$, so $T\ge\arctan(1/k)>1.27019$.
Use the directed equality and dot sign at $\ev A$, and
$\tau\ge.89605$ and free arrival of $W$ at $\ev x$, retaining
the signed height sum.
\end{itemize}

In the following table and in the flat tables, take mode
\ev{low} without a peak, or \ev{peak} inserting $\ev t$ in
every slot including both ends. Omit low in \ev{dip}.
In low use $h_0=.07$, and in peak use
$.07\le h_0=f_w(t)\le.63$. Require $f_w\le h_0$ at all
added samples. Use \eqref{eq:predict} throughout. With a peak
take the three axis cases at $\ev t$. In up its sector is
$[I,N_*]$ by the forbidden quadrant. In shallow and down use
$[V_W,I]$ if some later local letter is known at or before
trial one, otherwise $[V_R,I]$ if one is known by trial two,
and $\mathcal H$ otherwise. In this table the first set of such
letters is $\ev{xaAGo}$ (only $\ev A$ in dip), the second
$\ev{pBrJ}$. A tie at the leg can go on the assigned side.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Event&Words&$Z$&Failure witnessed\\\midrule
\ev{dip}&\ev{AxL}&$S$&$e_w(x)=h_0$ centrally\\
\ev E&\ev{xaL}&$S$&$E_+\ge S$\\
\ev P&\ev{oAL}&$S$&$P_+\le S$\\
\ev F&\ev{pBL}&$S-r$&$F_+\le S-r$\\
\ev J&\ev{ABL}&$S-r$&$J_+\le S-r$\\
\ev{Fq}&\ev{xapBL}, \ev{xpaBL}, \ev{pxaBL}&free&$E_+\ge F_+$\\
\ev{Jq}&\ev{xaABL}&free&$E_+\ge J_+$\\
\ev{FF}&\ev{pBLJr}&free&$F_++F_-\le0$\\
\ev{FJ}&\ev{pBLJG}&free&$F_++J_-\le0$\\
\bottomrule
\end{tabular}
\end{center}
For \ev{dip}, failure in peak gives equality by continuing
towards the leg, where $e_w>1$. Use $e_w(x)\ge.145$,
sector $\mathcal H$ and arrival of $W$. Low follows from
\ev{post}. This finishes the justification of
\cref{test:central}.

Elsewhere $\ev x$ realizes the large first abscissa, so
$e_x(x)\ge Z$ in $[V_W,N_*]$. Its subsequent level sample
$\ev a$ has $e_w=h_0$, descending and in $[V_W,I]$.
At $\ev o,\ev p,\ev r$ use $\epsilon(f_x-Z)\le0$ and
$[V_c,N_*]$ for $c=W,R,R$, respectively.
Each trial has $e_w\ge.145$ and (except in dip) $e_w\ge h_0$.
For \ev J and \ev{Jq}, and on the second half of \ev{FJ},
impose on both trial lines
\begin{equation}\label{eq:line}
              e_w+c\epsilon(e_x-Z)\le h_0.
\end{equation}
A free $Z$ can be any number between the two opposing bounds.
For instance in \ev{Fq} use $F_+\le Z\le E_+$ and place
the attaining $\ev p$ in any of the three slots relative to
$\ev x,\ev a$. In \ev{FF} the failure is symmetric so the peak
may always be assigned to the first half by reversal. All other
slots in the table are retained. These are all comparisons of
\cref{test:position}.

\subsection{Conflict and the choice of slope}
In all subsequent rows $Z$ denotes the limiting vertical $Z_0$.
Failure of $h>.07$ gives \ev{small}, $\ev{ABLJG}$, using
$-a\le Z\le b$ and all four trials with
\[
  f_w\le.07\le e_w,\quad f_w\le.63,\quad e_w\ge.145,\quad
  \epsilon(e_x-Z)\le0\le\epsilon(f_x-Z),\quad
  e_w+c\epsilon(e_x-Z)\le.07.
\]
Now $.07<h\le h_0=M_f$. In \ev{slope} orient a failure of
\eqref{eq:slope} first and insert its time $\ev t$ before
$\ev A,\ev B$ or $\ev L$ in $\ev{ABLJG}$, using each axis
case. Keep $M_f$ as the actual maximum independent of this
time. Impose at $\ev t$ both $f_w\ge h\pm k(f_x-Z)$.
This gives nine tests.

For \ev{slope} and all remaining conflict tests impose
\[
 .07\le h\le M_f\le.63,\qquad -a\le Z\le b,\quad
 M_f\ge y,\qquad M_f\ge f_w\ \text{at each added sample}.
\]
At a trial use $e_w\ge\max(.145,M_f)$, $f_w\le h$,
$\epsilon(e_x-Z)\le0$ and \eqref{eq:line} with $h$ in place
of $h_0$. At every trial and every sample with a locally later
trial impose $\epsilon(f_x-Z)\ge0$, and except in \ev{slope}
also $f_w\le h+k\epsilon(f_x-Z)$ by \eqref{eq:slope}.
This proves \cref{test:slope} using only earlier signs and
the following rule for $\ev t$.

Except in \ev{slope}, insert an actual maximizer $\ev t$ in
every slot with the three axis cases and $f_w(t)=M_f$.
For $\ev t$ in all these tests including \ev{slope} use the
peak sector rule with early letters $\ev{aiAG}$, also $\ev z$
in mode \ev{pass}, and second letters $\ev{BJX}$. If trial
one is locally earlier impose $e_w\ge M_f$ and arrival of $W$.
If trial two is earlier impose arrival of $R$ as well.
Indeed all these controls concern the first occurrence of
the indicated trial on the same half. In particular an up
sample cannot be central by \eqref{eq:central}.

\subsection{Words for the upper condition}\label{app:upper}
Use the times of \cref{sec:obstructions}, so $\ev x$ moves on
the selected return, $\ev i$ ends it, $\ev a$ witnesses the
later failure of goodness. $\ev X$ is a first endpoint target,
$\ev Y$ a cut. We use \ev{end} for the potential violation
in \cref{test:upper}(ii), \ev{roof} for a failed comparison at
$g_{1x}$, and \ev{meet} for one at the moving $e_x$. In conflict
the following words are used in mode \ev{clip} for witness
(i) and \ev{pass} for (ii). Only \ev{pass} needs \ev{edge}.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Event&Words before peak insertion\\\midrule
\ev{edge}&\ev{zaABLJG}\\
\ev{end}&\ev{xiaXABLJG}, \ev{xiaAXBLJG}, \ev{xiaABLJXG}, \ev{xiaABLJGX}\\
\ev{roof}&\ev{xiaAYBLJG}, \ev{xiaABLJYG}\\
\ev{meet}&\ev{xiaAYBLJG}\\
\bottomrule
\end{tabular}
\end{center}
Indeed a failure of the earlier-abscissa sign gives $\ev z$
at or before $\ev a$ with $e_x\ge Z$, $e_w\ge M_f$ in the
limit and sector $[V_W,N_*]$, by the endpoint rule of
\cref{sec:cuts}. Once this is excluded, a target $\ev X$
must follow $\ev a$ since its first abscissa equals $Z'$.
It is locally no later than trial two because the early cut
was chosen between trials. Each $\ev Y$ is itself between
trials. This accounts for all placements on both halves.
Use the same rows for a coincident $\ev a,\ev i$.

For flat use the following sixteen words, with the low and
peak rules of the first table.
\begin{center}\small
\begin{tabular}{ll}
\toprule
Event&Words before peak insertion\\\midrule
\ev{roof}&\ev{xiaKYL}, \ev{xiaLY}\\
\ev{end}&\ev{xiaXL}, \ev{xiaLX}\\
&\ev{xiaXAL}, \ev{xiaAXL}, \ev{xiaLXA}, \ev{xiaLAX}\\
&\ev{xiaLXp}, \ev{xiaLpX}, \ev{xiaXpL}, \ev{xiapXL}\\
\ev{meet}&\ev{xiaKYL}, \ev{xiaAYL}, \ev{xiaYpL}, \ev{xiapYL}\\
\bottomrule
\end{tabular}
\end{center}
Here $\ev A$ used on the second half denotes its \emph{local}
first trial. Require \eqref{eq:open} weakly,
$-a\le Z\le b$, $h_0\ge y$. For \ev{end}, \ev{meet} on
target side $\epsilon$, if $\epsilon Z\ge S_\epsilon$ take the
first word for that side without $\ev A,\ev p$. Otherwise
\eqref{eq:active} gives either a first trial with
\eqref{eq:line} ($\ev A$), or a minimizing second endpoint
$\ev p$ with $f_x=Z$ locally after trial one and at or before
trial two. Indeed $P_\epsilon>S_\epsilon$. Retain both orders
of $\ev X$ with either sample, and both orders of $\ev Y$
with $\ev p$. In the trial case $\ev Y$ is central.
Impose the weak sign of $\epsilon(Z-S)$ for the chosen branch.
The \ev{roof} words use no activity. The extra $\ev K$,
when present, records trial one with no line condition.

\smallhead{Common flat rules for upper and middle words}
At a trial take $e_w\ge\max(.145,h_0)$ and
$\epsilon(f_x-Z)\ge0$. Use \eqref{eq:line} at $\ev A,\ev B$
and equality there at $\ev D$. At $\ev p$ take
$f_x=Z$, $e_w\ge\max(h_0,.145)$, descending, $[V_R,I]$,
and arrival of $W$. For peak sectors use early letters
$\ev{aiADKG}$ and second letters $\ev{BpJ}$.
If any of these letters is locally later, or the peak is up,
use $\epsilon(f_x-Z)\ge0$. This follows through trial two,
and up must precede trial one. If any of $\ev{AKDJzG}$ is
locally earlier, take $e_w\ge h_0$ and arrival of $W$.
If any of $\ev{BJz}$ is earlier add arrival of $R$. The
stop $\ev z$ in flat middle words is locally after trial
two. At all non-peak, non-trial additional letters in flat
use descending. In the upper words this holds since the
moving vertical ordinate is at least $h'$ while $f_w<h'$,
and the other letters have first ordinate at least $h'$
or are central.

\smallhead{Incidence and upper comparisons}
Write $(\bar h,\bar k)=(h_0,0)$ in flat and $(h,k)$ in
conflict. Require $e_x\le Z\le f_x$ at moving $\ev x$ and
$\ev i$ and use through $(Z,\bar h)$ at $\ev i$, both
directions in $[V_W,(1,\bar k)]$. In flat $e_w\ge h_0$
at both times. At $\ev a$ take $e_x\le Z$ and
\[
 \bar h\le e_w\le \bar h+\bar k(Z-e_x),\qquad
 e_w\le M_f\quad\text{in conflict mode \ev{clip}} ,
\]
with the same sector. In flat also take $f_x\ge Z$ there.
In \ev{pass} replace these level conditions by
$M_f\le e_w\le h+k(Z-e_x)$ and use through $(Z,h)$ in
$[V_k,I]$. These are exactly the two witness alternatives
proved in \cref{sec:obstructions}.

At $\ev X$ take $e_x=Z$, $e_w\ge\bar h$ and
$\epsilon(f_x-Z)\ge0$. In flat the sector is local down
to east since the second endpoint is below the level and
strictly on the local right before taking limits. In conflict
take $[V_R,(1,k)]$ locally by trial order and
\eqref{eq:slope} at the perturbed centre. The latter uses
the retained strict inequality $f_w<g(f_x)$ there.
At $\ev Y$ use local straddling, $e_w\ge.145$,
$e_w\ge h_0$ in flat or $e_w\ge M_f,f_w\le h$ in conflict,
descending and arrival of $W$. For \ev{roof} impose also
the cut incidence in the local down-to-east sector through
$(Z+\epsilon t,\bar h)$ in flat, or in $[V_R,I]$ through
$(Z,\bar h+t)$ in conflict, for some $t\ge0$. These use
the open join in flat and the vertical upper point in conflict.
The limiting conflict inequality $f_w\le h$ uses the
\emph{early} cut rule.

Let $e,f$ now refer to $\ev x$ and $g_1,j_1$ to the target
$\ev X$ or $\ev Y$. In \ev{end} require the magnitude of
$z$ at the target first endpoint at most $|z_E|+|z_F|$ at
$\ev x$, since the moving vertical contact has the target
height. The following are the remaining rows.
\begin{itemize}
\item In flat \ev{end} or \ev{roof}, use through
$(g_{1x},g_{1w}+\rho)$ on the moving segment, $\rho\ge0$,
with $e_x\le g_{1x}\le f_x$, $e_w\ge g_{1w}+\rho$.
\item In conflict \ev{end}, use through $(Z,g_{1w}+\rho)$.
In conflict \ev{roof}, use through $(Z,h+\rho)$ and impose
$e_x\le g_{1x}\le f_x,\ e_w\ge g_{1w}$. The latter follows
at a failed comparison since $f_w\le M_f<g_{1w}$ before taking
limits. Here again $\rho\ge0$.
\item In \ev{meet} use a point $P=(e_x,e_w-\rho)$ on the first
cut with $\rho\ge0$, $g_{1x}\le e_x\le j_{1x}$,
$\bar h\le P_w\le g_{1w}$. Impose on that cut through $P$
and then $(Z,\bar h+t_0)$, and on the moving segment through
$(Z,\bar h+t)$ with $t\ge t_0\ge0$. The cut sector is local
down to east in flat and $[V_R,I]$ in conflict. Indeed the
failed comparison gives the point $P$ and descent puts it at
least as high as the vertical cut contact.
\end{itemize}
In all three tests the moving sector is the one already specified.
All inequalities are necessary at a failure, which proves the
reduction of \cref{test:upper}.

\subsection{Words for a middle return}\label{app:middle}
Take $\ev a,\ev x$ as in \cref{test:middle} with the same
endpoint controls at $\ev a$ as for an upper level witness,
never the cap alternative \ev{pass}. At $\ev x$ take descending,
$e_w\ge\max(.145,h_0)$ and arrival of $W$.
If a stop lies between samples $i,j$ in global order, reflection
of the second edge in the vertical plane through the centre gives
\begin{equation}\label{eq:turnchord}
 q_j-q_i\ge\norm{(f_{ix}+f_{jx}-2Z,\ f_{iw}-f_{jw},\
                         |z_{F_i}|-|z_{F_j}|)} .
\end{equation}
Indeed split the path at a crossing and reflect the first
subarc there. The height contraction only weakens the result.

In conflict use \ev{horiz} in mode \ev{clip} with words
\[
            \ev{aAxBLJG},\qquad\ev{aABxLJG},\qquad\ev{aABLxJG}.
\]
The first two place $\ev x$ after trial one with either
order relative to trial two, adding arrival of $R$ in the
second. The third is exactly \eqref{eq:turn} with the pass
and stop suppressed. Add both arrivals and the row
\eqref{eq:turnchord} for $\ev x,\ev J$. Insert all peaks as
before, using mode \ev{turn} in this third word except that
in $\ev{aABLxtJG}$ take two modes for each axis case.
If the stop lies between $\ev x,\ev t$, mode \ev{first} adds
their reflected chord and $f_x(t)\le Z$, since the peak is
locally no later than the first stop. Otherwise \ev{second}
adds the reflected chord for $\ev t,\ev J$. It is the actual
stop before passing to limits that supplies this disjunction.

For flat use the following twelve \ev{horiz} words and the
extra word below. The columns give the side of $\ev x$ and
its following pass in global order. Take low and all peak
insertions as in \cref{app:upper}.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Choice&$A,A$&$A,B$&$B,B$\\\midrule
$Z\ge S$&\ev{aKjxkL}&\ev{aKjxLzJ}&\ev{aKLxjzJG}\\
$Z<S$, active $F_+$, $\ev p$ first&
 \ev{aKpxkL}&\ev{aKpxLzJ}&\ev{apLxjzJ}\\
$Z<S$, active $J_+$ at trial one&
 \ev{aDjxkL}&\ev{aDjxLzJ}&\ev{aDLxjzJ}\\
$Z<S$, active $J_+$ only at trial two&
 \ev{aABjxkL}&\ev{aABjxLzJ}&\ev{aABLxjzJ}\\
\bottomrule
\end{tabular}
\end{center}
Use the weak sign of $Z-S$, the same weak interval bounds and
the common flat rows. In the middle column require $Z\ge0$
as the leg lies on the closed left return. The alternatives
are exhaustive by \eqref{eq:active}. In the second row the
minimizer $\ev p$ is after trial one and no later than trial
two. If $\ev x$ precedes $\ev p$, take instead
$\ev{aKjxpL}$ regardless of the following pass. In this word
$f_x(x)\ge Z$ and the contact direction is in $[V_R,I]$,
since trial two is still to come. In the last row both trial
lines satisfy \eqref{eq:line} and trial two succeeds at the
perturbed choices by \cref{sec:cuts}. Thus it is at or before
the cut. In the preceding row the equality at $\ev D$ records
the active first trial.

In the first two columns $\ev j$ when present is the preceding
pass, $\ev k$ the following one if still on $A$. In the third
column $\ev j$ is the following pass. Each $\ev z$ is the
actual stop on the second half supplied in
\cref{sec:obstructions}. At $\ev j,\ev k,\ev z$ use the same
central bounds as for $\ev x$, through $(Z,h_0)$ in
$\mathcal H$ for passes, and $f_x=Z$ in $\mathcal H$ for
the stop. Add arrival of $R$ at $\ev k$, $\ev z$, at $\ev j$
on the second half, and at $\ev j,\ev x$ whenever $\ev B$ is
earlier. At $\ev k$ impose \eqref{eq:turnchord} from the
initial bar, $\ev a$ and $\ev K$ if present. Each precedes
the first-half stop proved to exist before or at $\ev k$.
These choices are unaffected by dropping a pass from a word
when its other comparisons are unnecessary.

\smallhead{Spatial height and contact fraction}
In both cases let $G=E_a$ and denote the return point by
$P=(G_x-\rho,\ell,G_z)$ before folding, with $\rho\ge0$.
Use $\ell=h_0$ in flat. In conflict the left arm is
nondecreasing going outwards, with slope magnitude at most $k$,
so
\[
             G_w\le\ell\le\min(M_f,G_w+k\rho),\qquad
             e_w\ge\ell\ge f_w .
\]
Use through the projection of $P$ on ruling $\ev x$ in
$\mathcal H$ except for the narrower sector in $\ev{aKjxpL}$.
Let $U=|z_E|,V=|z_F|$ there, $z=|G_z|$ and $b_*=e_w-f_w$.
For the actual fraction $\theta$ from $E$ we have
\[
 e_w-\ell=\theta b_*,\qquad
 |(1-\theta)U-\theta V|\le z\le(1-\theta)U+\theta V\le U+V .
\]
Keep the last comparison $z\le U+V$. With renewed notation
$E,F,P$ for the folded points use true distances $D_0,D_1$
before folding as witnesses to
\[
 D_0\ge|P-E|,\qquad D_1\ge|F-P|,\qquad D_0+D_1\le D_* .
\]
At subdivision \ev{Dxx} bound the sum by the upper chord
rule on $s_x$ since it is the full length. Split $\theta$
from $[0,1]$ by bisection. On a cell $[l,r]$ impose
\begin{align*}
 l b_*&\le e_w-\ell\le r b_*,&
 z&\le(1-l)U+rV,\\
 z&\ge(1-r)U-rV,& z&\ge lV-(1-l)U,\\
 |P-E|&\le rD_*,& |F-P|&\le(1-l)D_* .
\end{align*}
These follow from the preceding relations and the true
subsegment lengths, with no division by a possibly vanishing
projected displacement. This completes \cref{test:middle}.

\smallhead{Ranges and counts}
All position coordinates and true contact distances are bounded
in magnitude by $D_*$, using the bar through the origin.
Auxiliary shifts and differences can be taken within $2D_*$,
and travelled lengths within $\Fcap+m_1$. In a free comparison
even a trial-line abscissa has magnitude at most $2D_*$, since
$0<e_w-h_0\le D_*$ and $c>1$. Use the actual corrections
and roots as in \cref{app:travel}. Thus the bound five in
\eqref{eq:dual} suffices. Counting all the slots and cases
gives the following check on the reduction.
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Group&Events&Leaves\\\midrule
Raw&6&160\\
Position, dip and small&170&9\,764\\
Slope&9&4\,241\\
Conflict upper including edge&444&17\,894\\
Conflict middle&75&6\,675\\
Flat upper&343&5\,399\\
Flat middle&322&47\,445\\\bottomrule
\end{tabular}
\end{center}

\section{Interval tests in a moving frame}\label{app:supports}

Here we derive the two six-way tests used on the core. Each is
a disjunction of affine inequalities. A choice of frame is a
certificate parameter, with its hypotheses checked each time.
The meaning of \emph{all intervening rulings} in these tests
is just continuity and future increments of the two lifted paths
of \cref{sec:causal}.

For two ordered samples $i,j$ choose rational unit spatial vectors
$e,f$ with $-1<c=e\cdot f<1$, put $h_*=\sqrt{2(1-c)}$,
$\eta_*=\sqrt{(1+c)/2}$, and on $Z=(t,v)$ take the linear
forms
\begin{align*}
 T(Z)&=2t-(e+f)\cdot v,\qquad X(Z)=(e-f)\cdot v,\\
 P(Z)&=((e+f)\cdot v-(1+c)t,\ (e\times f)\cdot v).
\end{align*}
We allow an arbitrary fixed rational rotation of $P$. The ordinary
Lorentz coordinates are $T/h_*,X/h_*,P/(h_*\eta_*)$.
Indeed expanding the Gram determinant of $e,f,v$ for the
square of the last component gives
\[
 |P|^2=\eta_*^2\big(T^2-X^2+h_*^2(|v|^2-t^2)\big).
\]
Also $T\ge0$ for future inputs. One may replace $(T,X)$ by $(CT-SX,CX-ST)$ for $C>0$,
$C^2-S^2=1$. We parameterize all such scalar pairs by
\[
                 (C,S)=((p+p^{-1})/2,(p-p^{-1})/2),\quad p>0.
\]

In both tests the first two alternatives are
$X(\mathcal U_i)\le0$ or $X(\mathcal U_j)\ge0$, using the chosen
coordinates. If both fail there is a zero in between. As in
\cref{lem:reflection}, $J$ runs through the two lifted path
increments and $\mathcal U_+=\mathcal U_i+\mathcal U_j$.

\smallhead{One rule for affine bounds}
Write
$(\T,\X,\PP)=(T/h_*,X/h_*,P/(h_*\eta_*))$.
Apply \eqref{eq:generalcross} in these coordinates. For each $J$ take
three scalars $a_J,b_J,l_J$ such that with either sign
\begin{equation}\label{eq:dualframe}
              a_J\pm\alpha\ \ge\ \norm{(b_J\pm\rho,l_J\pm1)}.
\end{equation}
By Cauchy--Schwarz on a future increment, the linear form
$a_J\T-b_J\X-l_Jv\cdot\PP$ dominates both $Q$ and $-Q$.
Apply it to $J^-$ and $J^+$ with opposite signs for $Q$.
Adding and maximizing the single remaining scalar product over
unit $v$ gives
\begin{multline}\label{eq:tilted}
 2\beta h_*\le
 -\alpha T(\mathcal U_+)+\rho X(\mathcal U_+)
 +\sum_J(a_JT(J)-b_JX(J))\\
 {}+\eta_*^{-1}\norm{P\big(\mathcal U_+-\sum_Jl_JJ\big)} .
\end{multline}
This avoids knowing either the time or the transverse direction
of the crossing.

\smallhead{Simple test}
Use the unboosted frame with $\alpha=\rho=l_J=0$, $\beta=1$.
For $\mathcal E,\mathcal F$ respectively use signs $\sigma=+1,-1$.
For any positive rational $p_J$ take $r=p_J/\eta_*$ and
$(a_J,b_J)=((r+r^{-1})/2,\sigma(r-r^{-1})/2)$.
Then \eqref{eq:dualframe} is equality. Multiply \eqref{eq:tilted}
by $\eta_*$ to obtain
\[
 2\sqrt{1-c^2}\le |P(\mathcal U_+)|+
 \sum_J\tfrac12\big(p_J(T-\sigma X)+(1+c)(T+\sigma X)/(2p_J)\big)(J).
\]
Round the root down and bound the planar norm by the maximum
of the four signed sums of its coordinates.

\smallhead{Tilted test}
Use the boosted frame. Take $\alpha^2+\beta^2=1$, $\beta>0$,
and hyperbolic pairs $(G,R),(t_J,z_J)$ as above. Put
$\rho=\beta R$ and
\[
 a_J=Gt_J-\alpha Rz_J,\quad b_J=\beta z_J,\quad
 l_J=\alpha Gt_J-Rz_J .
\]
Indeed $Gt_J-1\ge |Rz_J|$ since the difference of their squares
is $(G-t_J)^2$. Thus $a_J\ge1$. Expansion gives
\[
 a_J^2-b_J^2-l_J^2=1+\rho^2-\alpha^2,\qquad
 \alpha a_J=\rho b_J+l_J,
\]
precisely the two squared equalities in \eqref{eq:dualframe}.
Round $h_*$ and $\eta_*$ down, retaining a positive denominator.
Use the same four signed sums. All these root roundings are to
the grid $2^{-28}\Z$. With the first two alternatives, both
tests cover also coincident samples. In each archive record the
two letters and $e,f$ precede the two positive parameters for the
simple test, or the boost parameter, $\alpha,\beta$ and the three
hyperbolic parameters for the tilted test. The final pair
$(c',s')$ rotates $(u,v)$ to $(c'u+s'v,c'v-s'u)$.

\section{Dictionary for the spatial exclusions}\label{app:coretests}
This appendix proves the reduction of
\cref{test:height,test:pass,test:order} to the tests in
\ev{spatial.py}. Read all sample orders weakly, with the initial
and terminal bar understood. For every word use both ranges in
\eqref{eq:height}, the common metric rows of
\cref{sec:certificates}, and the simple (\ev{bridge}) or tilted
(\ev{ridge}, \ev{pages}) optional tests of \cref{app:supports}.
Use $z$ reflection to take a specified tilted or added support with
positive $z$ coefficient. Where this reflection is free, the
code may impose $z_F\ge z_E$ at the pass, or at the first
sample other than the bar and leg in a test without a pass. An
inequality bounding $h_0$ above bounds all three linear forms.
A lower bound tries one attaining support. Ordered comparisons
of heights at equal $z$ are comparisons of $w$.
Write $H_0=y+.25$, $H_1=y+.9$.

\subsection{Height}
For part (i) put $V=h_0(E_a)-\kappa x_{E_a}$, taking the first
endpoint concerned in $A$ by reversal. The excluded conditions
in \ev{bridge} are as follows. Impose $x_{E_a}\ge0$ whenever
$\ev a$ occurs.
\begin{center}\small
\begin{tabular}{lll}
\toprule
Test&Word&Condition\\\midrule
\ev{fixed}&\ev{aL}&$V\le H_0$\\
\ev{above}, \ev{tilted}&\ev{bL}&$h_0(F_b)-\kappa x_{F_b}\ge H_1$\\
\ev{plain\_joint}, \ev{tilt\_joint}&\ev{abL}, \ev{baL}, \ev{aLb}
 &$V\le h_0(F_b)-\kappa r_{F_b}$\\
\ev{two}&\ev L &$\min(A_-,B_+)\ge H=H_1$\\
\ev{both}&\ev{aL}&$H_0\le H\le H_1,\ V\le H\le\min(A_-,B_+)$\\
\bottomrule
\end{tabular}
\end{center}
The second and fourth rows, with reversal, also give
$M_*<H_1$. They are redundant by \eqref{eq:ceiling}.
The first and third give $R_*>\max(H_0,A_+,B_-)$.
If $\min(A_-,B_+)\ge H_0$ use the last row at that minimum.
This proves (i). Each pair of names in the table tries $w$ and
$(21w+20z)/29$ respectively as the lower support.

For (ii), \ev{ridge:right} in $\ev{aL}$ tests failure of the
first assertion by bounding all five linear forms above.
The \ev{joint} tests in $\ev{abL},\ev{baL},\ev{aLb}$ impose
exactly the antecedent (with $q_+$) and the reversed weak
inequality. For (iii), \ev{both} in $\ev{aL}$ takes $H=D_0$,
$x_{E_a}\ge0$, $h_0(E_a)\le H+\kappa x_{E_a}$ and the two
excursions below with local sign $+1$. No translation parameter
is needed here.

\subsection{Excursions and reflected chords}\label{app:excursions}
Suppose on $A$ a value $h(F)+\sigma\kappa x_F\ge H-\eps_0$
is required, $\sigma=\pm1$. Project to
\[
                  T=x-\sigma\kappa h,\qquad U=h+\sigma\kappa x .
\]
This increases lengths by at most $\sqrt{1+\kappa^2}<1.005$.
The endpoint $U$ levels $\sigma\kappa b,y$ are both below
$H-\eps_0$. Coordinate variations dominate $|b+\sigma\kappa y|$
and $2H-2\eps_0-\sigma\kappa b-y$, respectively. The norm of
the variations is at most the length by triangle inequality on
common refining partitions. Therefore
\begin{equation}\label{eq:trip}
 \norm{(b+\sigma\kappa y,\,2H-\sigma\kappa b-y)}
 \le1.005v+2\eps_0 .
\end{equation}
On $B$ substitute $a,L-m-v$ for $b,v$ in the reflected chart.
For $\ev{two},\ev{both}$ use both sides with sign $+1$.
In the first table $h=h_0$.

For a specified $Z=F_t$ on $A$, split at $Z$. One of the two
pieces starting at $Q,Y$ reaches the plane
$\nu\cdot V=H-\eps_0$ where $\nu\cdot V=\ell(V)+\sigma\kappa x_V$
for one unshifted support $\ell$. Indeed removing a downward
translation only helps. Reflect the starting point across the
plane and use triangle inequality at the crossing. Raising the
plane to $H$ moves the reflection by at most $2\eps_0$. Thus
for $(V,l)=(Q,q_t)$ or $(Y,v-q_t)$
\begin{equation}\label{eq:mirror}
 \norm{Z-V-2(H-\nu\cdot V)\nu/(1+\kappa^2)}
 \le l+2\eps_0 .
\end{equation}
In $\ev{both}$ take $Z=F_a$, with three or five supports as
appropriate. These are the six or ten choices of \ev W.

In fact the long \ev{ridge} test \ev{both} is redundant too.
If both wrong-sign maxima reach $D_0$, apply the linear support
$(.66,.75)$, of norm less than one, to the two left sides
of \eqref{eq:trip} with sign $+1$ and $H=D_0$. Addition gives
\[
 .585(a+b)+1.632 y+1.2-.24m\le 1.005(L-m)+.0004 .
\]
This fails already at $a+b=1.14$, $y=0$, $m=.55$, $L=2.271$,
and fails throughout the long range since
$a+b=\sqrt{1+m^2}>1.14$. The totals in \cref{tab:tests}
include all seven redundant events as checks.

In \ev{pages} for $\ev{ajkbL}$ and Contact choose $Z=F_b,F_i$
respectively. The split \ev P uses the following cover, by
\cref{lem:height}. Rows 1--3 are needed only for $H>J$, when
$h=h_0$. Use the signs shown in local charts in \eqref{eq:trip}.
\begin{center}\small
\begin{tabular}{clll}
\toprule
&Condition&Excursion&Optional split in $A$\\\midrule
0&$H\le J$, hence $H\le U_0$&none&\\
1&$A_+\ge H-\eps_0$&$A,-1$&\ev M, \eqref{eq:mirror}\\
2&$B_-\ge H-\eps_0$&$B,-1$&\\
3&$A_-,B_+\ge H-\eps_0$&$A,B,+1$&\ev W, \eqref{eq:mirror}\\
\bottomrule
\end{tabular}
\end{center}
In row 1 also use $R=\operatorname{Var}_A(x+\kappa h_0)$ in
place of the first component on the left of \eqref{eq:trip}.
Then $0\le R\le1.005v$ and
$R\ge b+\kappa y-2((1+\kappa^2)x_Z+\kappa H)$ by splitting at
$Z$ and \eqref{eq:sep}. For Contact $\ev{aiL}$ add $\ev k$
in $B$ to make $\ev{aiLk}$. Choose it attaining $B_-$ in row 2,
so \ev J may try each of the three original supports for the
excursion. It can be arbitrary in the other rows. Make these
choices for the actual band even if a split is never requested.

The split \ev Q in short $\ev{ajkbL}$, row 0, uses $H\le D_0$
or $n\le.30$. In short plain Contact $\ev{aiLk}$, row 2, it
uses $H\ge U_0$ or $n\ge.30$ or $-n\ge.30$. These follow
respectively from $H\le J$ and $H>J$ by \eqref{eq:height}.
The distinction between a reason for choosing a row and the
weaker inequalities imposed in that row is important. We need
one path through the tree for the actual geometry.

\subsection{Pass and order rows}
Use $D_0\le H\le H_1$ and $h_0(F)\le H+\kappa r_F$ at all
stations. The \ev{order} rows of \ev{pages} use exactly
\eqref{eq:badorder} and the three lists in \cref{test:order}.
The disjunctions at $\ev j$ are the \ev G splits. For $\ev{ajkbL}$
also impose \eqref{eq:whole} on the reversed half with
$(c,\sigma,r,k)=(3/5,4/5,-8/17,15/17)$.

For \cref{test:pass} split by a support $\ell$ active at $O$.
Use \ev{ridge} if it is added, so $\ell=q_+-\eta_+$ after
reflection, $H=D_0$, with nonnegative bias $\eta_+$.
Keep $\ell$ as well as $h_0$ in all half bounds on $F$.
For an original support use \ev{pages}, \ev{plain} for $w$,
\ev{tilt} for $(21w+20z)/29$. Ties are covered. The words are
those in \cref{test:pass}, including the extra $\ev k$ just
described for \ev{pages}. Use $w_{E_a}\le0$ in Ground.
Since $\ell-\kappa x$ is affine along the ruling, equals $H$
at the interior point $O$ and is smaller at $F_i$, we have
$\ell(E_i)\ge H+\kappa x_{E_i}$. In \ev{ridge}, Contact and
$\ev{iaLb}$, the \ev U split tries $\delta=\pm\kappa$ and uses
$h_0(F)\le W(x_F)$ at all samples besides bar and leg and
$\ell(E_i)\ge W(x_{E_i})$, $\ell(F_i)\le W(x_{F_i})$ by the
same reasoning. Repeated rows may be omitted.

For Ground and Level the projected displacements from $E_i$ to
$O$ and from $O$ to $F_i$ in $(x,\ell-\kappa x)$ lie on a
common ray through the vector origin. For \ev{ridge}, plain
Level $\ev{iaLb}$ and all Contact tests also keep $O$ itself,
with $x_O=0$, $\ell(O)=H$, $h_0(O)\le H$.
Use the successive displacements along $E_i,O,F_i$, inserting
$C$ after $O$ for Contact. Their true lengths sum to $|D_i|$
and dominate their norms. Each displacement lies on the full
ruling ray, including possible zero vectors. This justifies
the norm, total-length and direction rows. The total-length
test is an upper chord test with argument $s_i$.
In Contact, impose the abscissa and equal-$z$ comparisons of
\cref{test:pass} and $h_0(C)\le H+\kappa x_C$ by convexity.
When an added support is active also impose $\ell(C)\le H$.

In Level $\ev{iaLb}$ with an added support place its witness
from \cref{lem:height} in any of the five successive closed
time intervals. In the original tilted case, either $H\ge U_0$,
or $H<J$ and we can place the witness for $R_*\le H+\eps_0$
in the same way, or $J\le H<U_0$. The last possibility requires
the short range and $|n|\ge.30$ and is covered by the two extra
\ev{tilt\_plus}, \ev{tilt\_minus} tests with $H\le U_0$.
The first two possibilities form split \ev Z. In a placement
include both spatial endpoints, lengths travelled and chord
inequalities to their two neighbours. When $H\ge U_0$ the
sample may be arbitrary. Thus subdivision of its intrinsic
chords or direction can precede \ev Z.

Finally for short Contact $\ev{aiLk}$ the active original
support is nonincreasing along $E_i,O,C,F_i$ since it is $H$
at $O$ and at most $H$ at $F_i$. In tilt the increments of
$(21z-20w)/29$ have a common weak sign (split \ev T), and
in plain the chosen reflection gives nonnegative $z$ increments.
For plain take $V_t=w-H-tx$,
$t=.4,.8,1.3,2,3,5,9,16,30$. Since $V_t(O)=0$, either
\[
 V_t(E_i)\ge0,\quad V_t(F_i),V_t(C),V_t(E_a)\le0,
 \qquad\text{or}\qquad
 V_t(E_i)\le0,\quad V_t(F_i),V_t(C)\ge0 .
\]
Choose the first when $V_t(F_i)\le0$ and use $w_{E_a}\le w_C$,
$x_C\le x_{E_a}$. This proves the remaining \ev G splits also
for a ruling in $x=0$.

All variables besides $L$ here may be taken of absolute value
below five. The spatial coordinates and part lengths are bounded
by $1.375$ from \eqref{eq:diam}, since the band and origin
are in the convex hull of the boundary, of the same diameter.
Travel is below $3.22$, $H<y+d$, the bias is below $1.375$ by
its witness, the variation is bounded as above, and the two
roots from \eqref{eq:whole} are at most $(1+8/17)3.22<5$.

\section{Guide to replication}\label{app:implementation}

\noindent Verification materials on Zenodo: \url{https://doi.org/10.5281/zenodo.25758778}

The supplementary archive contains the four compressed witness
streams, a verification program and a line for each event in
\ev{verification/coverage.csv}. From the extracted directory run
\begin{center}
\ev{python3 -BEOS check.py}
\end{center}
with CPython 3.11 or later (tested on 3.12 and 3.13). This disables assertions and
suppresses site packages. There are no third-party Python imports.
The driver checks the two rows in \cref{sec:hand}, then runs
a second angular calculation, the rejection
tests in \ev{negative.py}, a separate tree parser and the numerical
check, then compares the generated event table with the supplied
one. The input files,
including the order of samples and weights, are bound to the
distribution by SHA-256 digests. The digests are for integrity.
It is the arithmetic and coverage check that proves the exclusions.

\smallhead{Where to inspect the reductions}
\ev{catalogue.py} gives the products and interleavings of words
described in \cref{app:coretests,app:frametests}. At every
event there is one line for the word with its case labels.
In the three core archives the following line specifies the
list of optional frames of \cref{app:supports}. Each further
line is a split request beginning with an asterisk or a list of
signed integers. There is no instruction to prune a node without
a certificate.
\ev{geometry.py} implements common points, secants and directions.
Its \ev{Model.rows} method assembles the systems specified by
the constructors in \ev{spatial.py} and \ev{framing.py}.
\ev{angles.py} supplies the scalar enclosures. The supplementary
guide works through two leaves using \ev{show\_leaf.py}.
The proof of \eqref{eq:dual} corresponds to \ev{contract} in
\ev{algebra.py}. Coefficients are integers over row denominators.
The only large-integer operations needed are elementary arithmetic,
comparisons and integer square roots.
\ev{verify.py} handles the stack, counts and input checks.

\smallhead{A second arithmetic check}
An optional Lean replay emits integer matrices from the same
independently reconstructed rows. It deletes scalar constraints
of weight zero and whole cones of weight zero, retaining every
coordinate of any other cone. This is a relaxation. It clears
denominators by a common positive multiplier and takes one
column per variable. In each batch the proposition reduced by
the kernel is acceptance of a concrete list of such jobs.
A generic soundness theorem relates acceptance to infeasibility
over the reals. For the original domains, with framing cutoff
$2.23607$, this was checked on all $278\,488$ leaves, in $8\,704$
groups of at most 32. The main Python check uses the same dual
vectors with the framing rows rebuilt at $\Fcap$. The accompanying
report distinguishes the two domains and specifies the exact
coverage of the additional Lean checks.

Interpreting a geometric event, generating the list of domains and identifying
each emitted integer system with a relaxation of that event
are separate obligations. The proof of the geometric theorem
uses the ordinary mathematical arguments of the text together
with exact computation.

\bibliographystyle{abbrv}
\bibliography{references}
\end{document}